\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\DeclareMathOperator{\Tr}{Tr}

\newcommand{\E}{\mathbb E}
\newcommand{\I}{\mathcal I}

\newcommand{\D}{\mathcal D}
\newcommand{\R}{\mathbb R}
\newcommand{\id}{\mathrm{id}}

\newcommand{\dd}{\mathrm d}

\newcommand{\Bnd}{\mathcal B}

\newcommand{\PP}{\mathbb P}

\newcommand{\Frob}{\mathrm{F}}
\DeclareMathOperator{\rank}{rank}

\numberwithin{equation}{section}
\hypersetup{pdftitle={An area law for free fermions under strong local monitoring},pdfauthor={Zirun Nie}}
\begin{document}
\begin{center}
{\fontsize{19bp}{23bp}\selectfont\bfseries An area law for free fermions under\\strong local monitoring\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 4.0, 27 December 2026
\end{center}

\noindent\textbf{Abstract.}
We prove a strong-monitoring area law of the kind requested by
Fava, Piroli, Bernard and Nahum for one flavor of free fermions.
On a chain, a positive occupation readout rate $a$ suffices if
$a\ge28h+600\nu$, where $h$ bounds deterministic hopping and
$\nu$ bounds the Brownian variance on each bond.
For every $a>8h$ we also give a positive admissible noise budget.
The estimate holds for arbitrary initial density matrices at all
positive R\'enyi orders after a logarithmic transient.
At orders at least one half we control the exponential moment
of the entropy. We allow pairing and both diffusive and Poisson
measurements. We obtain area bounds on bounded-degree graphs at
orders at least one half and on fixed-dimensional lattices at
all positive orders. We follow odd local parities in two copies
of the same record. Separating the deterministic insertions from
the noise and averaging a signed Cauchy formula lowers the required
rate. Lean verifies the four main theorems, including the
improved rates and the identification of the instrument with
the adapted solution at each fixed time.

\section{Local measurements and the fermionic area law}

Consider a fermion shared between two neighboring sites. Reading the
occupation at either site kills the matrix element between $|10\rangle$
and $|01\rangle$. Under continuous monitoring the two occupations leave
overlapping distributions of records. Their overlap gives a rate at
which coherence is lost. We ask how this local rate competes with
hopping throughout a large system.

There are two reasons to keep the record in this calculation. A random
phase can give zero mean coherence while leaving the absolute value
unchanged on every trajectory. Also, a measurement can correlate
previously distant sites by conditioning on its outcome. A path
following a particle forward in time misses such connections.
Our expansion keeps the absolute value inside the record integral and
permits paths to turn in time.

\subsection{Occupation monitoring on a chain}
There is one complex fermion $c_j$ per site and $n_j=c_j^*c_j$.
On an open chain of $L\ge1$ sites we allow on-site number potentials
and even quadratic interactions on the bonds. The deterministic
interaction on one bond has operator norm at most $h$. The sum of
squared norms of its independent Brownian Hamiltonian coefficients is
at most $\nu$. Ordinary hopping of amplitude $J$ has $h=|J|$.
Pair creation and annihilation are allowed.
Independently at each site we read the occupation by Poisson projections
of rate $\mu$, diffusive readout of strength $\gamma$ and phase $\phi$,
or both. In the convention of Section~\ref{law} the relevant rate is
\begin{equation}\label{rate}
                 a=\mu+\tfrac12\gamma\cos^2\phi .
\end{equation}
We condition on the readouts and on the realized Hamiltonian. Write
$\rho_t$ for the conditional state and $\E_\rho$ for physical
expectation given initial state $\rho$.

Let $A$ be any set of modes and $\partial A$ the bonds with exactly
one endpoint in $A$. The state on $A$ is the restriction to its
fermion algebra, or equivalently the partial trace after placing the
modes of $A$ first in fermionic order. Entropies are in nats.
We write $S_\alpha(\sigma)=\log\Tr\sigma^\alpha/(1-\alpha)$
for $0<\alpha\ne1$ and $S_1(\sigma)=-\Tr\sigma\log\sigma$.

We state the bounds first with the rates proved in the second
version. Theorem~\ref{bridge98} relaxes the required rates.

\begin{theorem}[Trajectory area law]\label{area}
Suppose $a>0$ and either
\begin{equation}\label{chainrates}
       \nu=0,\quad a>8h
       \qquad\text{or}\qquad a\ge256h+8192\nu .
\end{equation}
For every $\alpha>0$ there are $C_\alpha,c_\alpha>0$ depending
only on the rate bounds and the order such that, for all $t\ge0$,
\begin{align}
 \E_\rho S_\alpha((\rho_t)_A)
   &\le C_\alpha\bigl(|\partial A|+ |A|e^{-c_\alpha t}\bigr)
                         &&\text{for even Gaussian inputs},\label{mainent}\\
 \E_\rho S_\alpha((\rho_t)_A)
   &\le C_\alpha\bigl(|\partial A|+ L e^{-c_\alpha t}\bigr)
                         &&\text{for arbitrary inputs}.\label{generalent}
\end{align}
For arbitrary inputs and $\alpha\ge1/2$ we have the stronger bound
\begin{equation}\label{expo}
  \log\E_\rho \exp S_\alpha((\rho_t)_A)
      \le C_\alpha\bigl(|\partial A|+|A|e^{-c_\alpha t}\bigr).
\end{equation}
For an initial occupation-basis vector the transients in
\eqref{mainent} and \eqref{expo} may be omitted.
\end{theorem}

For example, taking $A$ to be the entire system shows that the time
to reach any fixed mean entropy tolerance is at most logarithmic in
$L$, uniformly over the initial state. For pure inputs the entropy of
a half-chain measures bipartite entanglement. There is a simple check
on the size dependence. With no hopping, only Poisson measurements,
and a maximally mixed input, every unread site contributes $\log2$.
The answer is exactly $|A|e^{-\mu t}\log 2$. Thus a volume term at
finite times is necessary and the logarithmic timescale occurs even
without hopping.

Write $Z_i=1-2n_i$. An operator $O$ is odd at $i$ if $Z_i O Z_i=-O$,
and even there if $Z_i O Z_i=O$. An odd endpoint at the top of our
expansion has to connect to another odd endpoint or reach the input.

\begin{theorem}[Coherence]\label{coherence}
Under \eqref{chainrates} with $a>0$ there are $u>1$ and $v>0$
independent of $L$ such that for every initial state and
$\|O\|_\infty\le1$ odd at $i,j$ with $i\ne j$ and even at every
other physical site,
\begin{equation}\label{coh}
  \E_\rho |\Tr O\rho_t|
  \le \max\{u^{-|i-j|},\tfrac{21}{20}e^{-vt}\}.
\end{equation}
For a test odd at one site and even at all others the bound is
$\tfrac{21}{20}e^{-vt}$.
An arbitrary finite spectator may be included in the state and the
observable. Under the second bound in \eqref{chainrates} we may take
$u=21/20$ and $v=(a/2)\log(21/20)$.
\end{theorem}

\subsection{Graphs and initial states}
The model makes sense on any finite simple graph on $L$ sites of
maximum degree at most $\Delta$, where $\Delta\ge1$. Use the same
local bounds on the edges and assume $a>0$ and either
\begin{align}
    &\nu=0,\qquad a>4\Delta h,                         \label{static}\\
    &\text{or}\qquad a\ge512\Delta h+32768\Delta^2\nu. \label{white}
\end{align}
\begin{theorem}[Bounded degree]\label{graphs}
Under \eqref{static} or \eqref{white}, the two coherence estimates of
Theorem~\ref{coherence} hold with graph distance, $u^{-\infty}=0$,
and the graph parameters in Section~\ref{params}. Theorem~\ref{area} holds at
every order $\alpha\ge1/2$. For $0<\alpha<1/2$ it also holds if
\begin{equation}\label{shellsum}
 \sum_{i\in A} u^{-d(i,A^c)\,2\alpha/(1-2\alpha)}
                    \le C|\partial A|.
\end{equation}
Constants may also depend on $\Delta$ and the constant in
\eqref{shellsum}. In particular the estimates hold at all positive
orders for finite subgraphs of any fixed-dimensional cubic lattice.
The whole-system purification bound holds at all positive orders on
every graph under these rate bounds.
\end{theorem}

\subsection{Improved rates and small noise}

\begin{theorem}\label{bridge98}
The conclusions of Theorems~\ref{area}--\ref{graphs} hold, with
the parameters of Section~\ref{separate}, under any one of the following
sufficient conditions, always with $a>0$.
\begin{align}
 &a\ge 28h+600\nu &&\text{on an open chain},\label{newchain}\\
 &a\ge 18\Delta h+232\Delta^2\nu &&\text{on a graph},\label{newgraph}\\
 &a>4\Delta h,\qquad
       (a-4\Delta h)^3\ge336\Delta^2\nu a^2
           &&\text{on a graph}.\label{bridge}
\end{align}
One may take $\Delta=2$ for a chain in the last two conditions.
The restriction \eqref{shellsum} for low orders on a general graph
uses the spatial parameter $u$ chosen in Section~\ref{separate}.
In \eqref{coh} the temporal prefactor $21/20$ is unchanged.
\end{theorem}

For example, suppose $4\Delta h<a$ has already been fixed. Then
every noise budget up to $(a-4\Delta h)^3/(336\Delta^2a^2)$ still
gives the area law in the same geometries and orders.

\paragraph{Difficulties in estimating two-point functions.}
Summing individual entries of a covariance matrix pays up to $L$
times for a single row. Instead we test the whole row against one
linear combination of Majorana operators, with the direction chosen
after seeing the record. On a graph even the number of sites at a
given distance can grow exponentially. We count a component a second
time starting from a boundary edge, so that the choice of its source
is already included in the count.

A separate difficulty arises for an arbitrary initial state.
Consider on four sites the pure state
$(|0000\rangle+|1111\rangle)/\sqrt2$. Its two-point functions agree
with those of the maximally mixed state, despite the four-site
coherence. To treat such inputs take two copies on the same record.
A local swap between the copies can be moved through a whole
component. If it reaches neither the cut nor the beginning of the
experiment, the swap disappears. This gives \eqref{expo}. To reach
lower orders we continue the rotation implementing the swap to a
real exponential. The resulting estimate tests how many modes of
the record operator can still be occupied at once. It is the
number of such modes that controls the cost of small eigenvalues.

\paragraph{Relation to earlier work.}
Proposed weak-monitoring behaviors include a logarithmic
phase \cite{ABD} and eventual saturation at a very large scale
\cite{PGM,FPBN,NVSS}. Fava, Piroli, Bernard and Nahum
\cite[Sec.~V.A]{FPBN} ask for a rigorous area law at strong
monitoring and one flavor. We address that regime directly on the
lattice, including white-noise hopping. The all-rate question in
\cite{B21} remains open here. The Poisson model appears in
\cite{PGM}, the readout phase in \cite{NVSS}, and related symmetry
classes with Majorana dynamics in \cite{majorana}. For work on the
two-dimensional problem see \cite{CB}. L\'oio, De Luca, De Nardis
and Turkeshi \cite{Loio} study purification times numerically in
monitored fermion circuits, including logarithmic scaling in a
purifying phase. Our bounds hold at finite times under the specified
continuous-time dynamics.

The Gaussian entropy formula is classical \cite{Peschel,areaReview}.
The first version of this work bounded individual correlations on a
chain and gave an $L^2$ transient for Gaussian inputs. The second version introduced the row estimate, the
boundary count and the two-copy argument. Sections~\ref{signedprice}
and~\ref{separate}, added in the third version, improve the noise
bounds in two steps. In this fourth version we extend the Lean
verification from the mean bound at stronger rates to all four
theorems above. Section~\ref{checks} describes the formal statements.

\section{Records and trace norms}\label{law}

\subsection{The linear evolution}
Fix an ordering of the modes. For a set of sites we use its
fermion algebra, generated by $c_i,c_i^*$ on those sites.
In the occupation basis a bond joining nonconsecutive sites may
carry a parity string. We will reorder the modes within each layer
when taking tensor products.
Write $H_0$ for a sum of one-site number potentials, $H_e$ for
the deterministic terms on bonds $e$, and $B_{ek}$ for the
self-adjoint noise coefficients there. The letter $k$ ranges
over a finite list. We assume
\[
 [H_e,Z_i Z_j]=[B_{ek},Z_i Z_j]=0\quad(e=\{i,j\}),
 \qquad
 \|H_e\|_\infty\le h,\quad \sum_k\|B_{ek}\|_\infty^2\le\nu .
\]
Each $H_e$ and $B_{ek}$ is even and quadratic, with both modes on
the edge. We include scalar multiples of the identity among the
allowed quadratic terms. Coefficients may be bounded deterministic
measurable functions of time.
In the deterministic estimate \eqref{static} we first move all
one-site and scalar terms into $H_0$ and measure $h$ afterwards,
so $Z_i H_e Z_i=-H_e$ at each endpoint. A hopping term
$Jc_i^*c_j+\bar Jc_j^*c_i$ and its pairing analogue
have this property. An isotropic complex hopping increment with
$\E|\dd J|^2=\mathcal J\,\dd t$ is represented by the real and
imaginary hopping matrices with coefficients
$\sqrt{\mathcal J/2}$. Thus $\nu=\mathcal J$ for that model.

Put $Q_i=n_i-1/2$. Under a reference measure let $W_{ek}$ and
$Y_i$ be independent standard real Wiener processes. Between
projective measurements use the linear It\^o equation, starting
with $K_0=I$,
\begin{align}
 \dd K={}&\left[-i\left(H_0+\sum_e H_e\right)
       -\frac12\sum_{e,k} B_{ek}^2
       -\frac\gamma2\sum_i Q_i^2\right] K\,\dd t \nonumber\\
 &{}-i\sum_{e,k} B_{ek}K\,\dd W_{ek}
      +\sqrt\gamma e^{i\phi}\sum_i Q_i K\,\dd Y_i .\label{sde}
\end{align}
The Hamiltonian part is the It\^o form of unitary Stratonovich
evolution. Independently, site $i$ has a Poisson clock of rate
$\mu$. At a ring replace $K$ by $P K$, using counting measure
on $P=n_i,1-n_i$. Integrating the records, denoted by $\dd\xi$,
includes summation over these labels and averaging over clocks
and Wiener paths. This convention for a record uses no extra
probability $1/2$ at a projection.

For an interval let $\I(X)(\xi)=K(\xi)XK(\xi)^*$.
The integrated map is trace preserving. Indeed the It\^o drift
of $K^*K$ vanishes and at a ring $\sum_P P^*P=I$. Finite
dimension and bounded coefficients ensure integrability on
finite intervals. The physical law and state for input $\rho$ are
\[
     \dd\mathbb P_\rho(\xi)=\Tr(\I(\rho)(\xi))\,\dd\xi,\qquad
     \rho_t(\xi)=\frac{\I(\rho)(\xi)}{\Tr(\I(\rho)(\xi))}.
\]
The value on a zero-weight record is immaterial. Applying this
construction on consecutive intervals gives the same law,
since successive normalizations cancel. In particular
\begin{equation}\label{born}
 \E|\Tr O\rho_t|=\int|\Tr O\,\I(\rho)(\xi)|\,\dd\xi .
\end{equation}
This is the linearization used below. We keep the norm inside
the integral throughout.

\subsection{A bound stable under adjoining sites}
For a linear map $D$ with record output define
\[
 |D|_*=\sup_{b\ge1}\ \sup_{\|X\|_1=1}
            \int \|(D(\xi)\otimes\id_b)X\|_1\,\dd\xi .
\]
All matrix inputs, including non-Hermitian ones, enter the
supremum. Independent tensor products have norm at most the
product of these bounds. Apply one map with the remaining sites
as spectators and integrate successively. The same argument
works for time composition with fresh records.

An instrument $\I$ above has $|\I|_*=1$. More generally, if
$\int K^*K\,\dd\xi\le A I$ and $\int L^*L\,\dd\xi\le B I$,
then the record map $X\mapsto KXL^*$ has norm at most $\sqrt{AB}$.
For a rank-one input this is Cauchy--Schwarz on the two vector
norms. A singular value decomposition proves the assertion at
every matrix level.

The local projections onto even and odd operator spaces are
\[
                 \Pi_i^\pm(X)=\tfrac12(X\pm Z_i X Z_i).
\]
They have norm at most one, including spectators. For an isolated
site the instrument preserves the two spaces and satisfies
\begin{equation}\label{isolated}
              |\I_i\Pi_i^-|_*\le e^{-a\tau}
\end{equation}
on an interval of length $\tau$. A clock ring kills both
off-diagonal blocks. With no ring the diagonal amplitudes for
$Q_i=\pm1/2$, up to a phase from $H_0$, are
\[
 k_\pm=\exp\left(\pm\frac{\sqrt\gamma}{2}e^{i\phi}\Delta Y
                -\frac{\gamma\tau}{8}(1+e^{2i\phi})\right).
\]
The two off-diagonal blocks are multiplied by conjugate
numbers of modulus $|k_+k_-|=e^{-\gamma\tau\cos^2\phi/2}$.
Their phases act by diagonal unitary conjugation. Multiplying
by the no-ring probability proves \eqref{isolated}. In
particular a purely unitary readout, $\cos\phi=0$, contributes
no decay in this estimate.

\section{A finite interval of hopping}

Within a time interval of length $\tau$ write $E$ for the set
of spatial bonds. For $F\subset E$ let $\I_F$ use just the
bonds in $F$, keeping the on-site dynamics and every readout.
Unused Brownian coordinates may be retained with their reference
measure. On each record define the mixed difference
\begin{equation}\label{mobius}
     \D_F=\sum_{G\subset F}(-1)^{|F|-|G|}\I_G,
       \qquad \I_E=\sum_{F\subset E}\D_F .
\end{equation}
A connected component of $F$ will be called a block $I$.
We record its actual edge set as well as its vertices. Write
$k(I)$ for its number of edges. An isolated vertex forms a block
with $k(I)=0$.

Order the modes by blocks, transporting occupation basis vectors
by the unitary induced by the permutation on exterior powers.
For instance, the interchange of two occupied modes contributes
a minus sign. In this order every even operation in a block acts
on its own tensor factor. Increments from disjoint blocks are
independent, so the stochastic propagator factors by the product
rule, with zero cross variation between blocks. Since the
permutation is fixed for all $G\subset F$, the alternating sum
in \eqref{mobius} also factors. Denote the factors by $D_I$.
On an isolated site this factor is $\I_i$. Local $Z_i$ and the
projections $\Pi_i^\pm$ follow their sites under reordering.
At the end of the layer we undo the permutation, at no cost in
trace norm or in the presence of a spectator.

\begin{lemma}\label{price}
For each $R>1$ put
\[
       \eta_R=\frac{\exp((2Rh+2R^2\nu)\tau)}{R-1}.
\]
Then $|D_I|_*\le\eta_R^{\,k(I)}$. If $\nu=0$, one may instead
take $\eta=e^{2h\tau}-1$. In the latter case a two-site factor
is a sum of a first-order term of norm at most $2h\tau$
and a remainder of norm at most $e^{2h\tau}-1-2h\tau$.
The first term interchanges the two local parities at each
endpoint, meaning that even becomes odd and odd becomes even.
\end{lemma}

\begin{proof}
For each chosen bond in $I$ introduce a complex parameter $z_e$.
Multiply $H_e$ and $B_{ek}$ by $z_e$, using $z_e^2B_{ek}^2$
in the It\^o drift. The holomorphic extension of the record map is
\[
                   X\longmapsto K_z X K_{\bar z}^* .
\]
For $|z_e|\le R$, the mean squared norm of $K_z f$ is at most
\begin{equation}\label{gron}
          \exp\big((2Rh+2R^2\nu)k(I)\tau\big)\|f\|^2.
\end{equation}
Indeed the drift in the squared norm from a deterministic
bond is bounded above by $2|\Im z_e|h$ times the squared norm.
A noise coefficient contributes
$(|z_e|^2-\Re z_e^2)B_{ek}^2=2(\Im z_e)^2 B_{ek}^2$ in
the quadratic form. The on-site terms still cancel and the
projections preserve the sum of squared norms. Integrate and
apply Gronwall. This also bounds the norm $|\cdot|_*$ of the
displayed map by the exponential in \eqref{gron}.

For clarity, the holomorphy here holds in the integrated norm.
Between fixed projection times Picard iterates are vector-valued
polynomials on each input vector. It\^o isometry and the ordinary
integral Cauchy--Schwarz inequality bound the mean squared
successive differences on any closed polydisc by
$C_0(C_1 t)^j/j!$ at iteration $j$, by iteration of an integral
inequality. Thus convergence is locally uniform in $L^2$ for
the Wiener records. With finitely many fixed rings, composition
on independent intervals gives the same conclusion, also after
summing their finitely many labels. The bound \eqref{gron} holds
conditional on the clock times after summing labels. Integrating
over clocks therefore preserves the Cauchy formula by Fubini.
Products of the two amplitudes converge in $L^1$ by
Cauchy--Schwarz. This argument works at any fixed spectator
dimension, with the same bound \eqref{gron}.

For a monomial the alternating sum over evaluations at zero and
one retains exactly the terms of positive degree in every variable.
Cauchy's coefficient bound on $|z_e|=R$, followed by summing
$\sum_{j\ge1}R^{-j}=1/(R-1)$ for each edge, gives the first claim.

When $\nu=0$, expand in the deterministic bond generators
$\mathcal L_e X=-i[H_e,X]$, leaving the on-site instruments
intact between insertions. This is variation of constants for the
linear equation on density matrices. More explicitly, iterating
the integral equation with the on-site record propagator from
each insertion time to the next gives the ordered series.
It solves the equation by substitution, including multiplication
by the same projection maps at the clock rings. Integration of
the norms is justified by the exponential majorant below.
For $m_e$ occurrences of each bond, the sum over orders of
the simplex volumes is $\tau^{\sum m_e}/\prod_e m_e!$.
Each insertion costs at most $2h$ and each intervening
instrument costs one. Keeping $m_e\ge1$ gives
$(e^{2h\tau}-1)^{k(I)}$. For one edge the term $m_e=1$
flips both parities because $Z_iH_eZ_i=-H_e$ at each endpoint
and on-site evolution preserves local parity. The sum over
$m_e\ge2$ gives the stated remainder.
\end{proof}

The factor $R^2\nu$ is the reason for using a nonzero time
interval in the Brownian case. With $R$ of order
$(\nu\tau)^{-1/2}$ the price of a bond is of order
$\sqrt{\nu\tau}$ for small $\tau$. Sending $\tau$ to zero
would make this price larger than the first-order gain
$1-e^{-a\tau}$ from observing a single site.

\section{Following an odd endpoint}\label{component}

Divide the interval into $M\ge1$ layers of length $\tau$.
The first layer may have a different length in the product-state
argument below. A cell is a site in a layer. Expand each layer by
\eqref{mobius}, drawing the chosen horizontal bonds. At every
interface, including the initial and final ones, insert
$\id=\Pi_i^++\Pi_i^-$ at every site. Draw a vertical edge precisely
for the odd choice. At the initial and final interfaces these edges
end in external legs. Every retained summand has the following
properties, after dropping zero terms.
\begin{enumerate}
\item Each block has an even total number of incident vertical edges
on its two sides together. Its map commutes with simultaneous
conjugation by the $Z_i$ on that block. Unequal total parities of
input and output give zero.
\item A test operator of definite local parities sees only the
corresponding final legs. This follows by moving the final
projections across the trace.
\end{enumerate}

Fix a final odd leg at site $i$. Its connected component $C$ in the
undirected spacetime graph specifies every visited block, including
its exact horizontal edges, and every incident vertical label. When
using the refined one-edge estimate of Lemma~\ref{price} also specify
the term label on visited one-edge blocks. Denote by $b(C)$ the
total number of horizontal bonds, counted with their layers, and by
$m(C)$ the number of visited blocks. We count a block once even if
several paths enter it.

\begin{lemma}[Exterior summation]\label{resum}
Fix the component at $i$ and sum all terms away from it, including
all unspecified final labels. The resulting record map $D_C$
satisfies
\begin{equation}\label{cost}
 |D_C|_* \le W(C)=\prod_{I\subset C} w(I),\qquad
  w(I)=\begin{cases}
          e^{-a\tau}, & k(I)=0,\\
          \eta^{k(I)},& k(I)>0 ,
       \end{cases}
\end{equation}
where the product is over visited blocks and $\eta$ is an applicable
price from Lemma~\ref{price}. For the refined estimate use the
individual prices of the labeled terms.
\end{lemma}

\begin{proof}
Every horizontal bond incident to a visited block is determined.
In particular an unchosen chord joining two of its vertices must
remain absent. All other bonds are unrestricted. Summing the mixed
differences there restores the full instrument on the graph induced
by the remaining vertices of that layer. Every unspecified vertical
choice sums to the identity. At an interface from a visited cell to
an unvisited one the label is fixed to be even. These sums are
independent because every way to extend the free labels leaves
the component of the root unchanged. We can include extensions
annihilated by projections elsewhere.

After the reordering of Section~\ref{law} and the block factorization,
the layer contains the visited maps and a full instrument on the
remaining sites. A visited singleton has an incident odd edge, hence
two by parity. Its lower projection can be included in
\eqref{isolated}. We use each interface projection once, charging
at most one for those left over. The tensor and composition bounds
for $|\cdot|_*$ prove the assertion. They apply to arbitrary matrix
inputs and allow entanglement across the blocks.
\end{proof}

Call a component \emph{initial} if it has an initial leg and
\emph{closed} otherwise. An initial component visits every layer,
so $m(C)\ge M$. For a closed component the parity rule, summed over
its blocks, gives an even number of final legs. If the test has
exactly two odd sites $i,j$, a contributing closed component thus
has to contain both final legs, and $b(C)\ge d(i,j)$.
For a single odd site there are no contributing closed components.

\subsection{The entire row in a single test}\label{rowtest}
Let $w_{2j-1}=c_j+c_j^*$ and $w_{2j}=i(c_j^*-c_j)$ be Majorana
operators. They are self-adjoint unitaries with
$w_r w_s+w_s w_r=2\delta_{rs}I$. For an index $r$ at $i\in A$,
let $J$ be any set of Majorana indices outside $A$. We can include
additional fermions with trivial dynamics in this complement. In
the occupation order with these modes last, their Majoranas carry
the physical parity string and are even at each physical site.
Write
\[
 x_s(\xi)=\Im\Tr(w_r w_s \rho_t(\xi)),\quad s\in J,\qquad
 W_y=\sum_{s\in J}y_s w_s,\quad y\in\R^J .
\]
The anticommutators give $W_y^2=\|y\|_2^2 I$ and
$\|W_y\|_\infty=\|y\|_2$.

For every component at $i$ its output $D_C(\rho)$ is fixed before
we choose $y$. We can omit all components incompatible with every
test $w_r w_s$, $s\in J$. For a remaining closed component the
second final leg is a physical site outside $A$ represented in $J$.
Other final labels outside the component were summed in
Lemma~\ref{resum}. This is important when the second endpoint
varies. For almost every record, writing $p=\Tr\I(\rho)$, we have
\[
 p(\xi)\, y\cdot x(\xi)
   =\sum_C \Im\Tr\big(w_r W_y D_C(\rho)(\xi)\big)
   \le \|y\|_2\sum_C\|D_C(\rho)(\xi)\|_1 .
\]
The equality is simultaneous for all $y$ by linearity in finitely
many coordinates. Set $y=x(\xi)$ and divide when the norm is
positive. Integrating gives
\begin{equation}\label{rowprice}
              \E_\rho\|x\|_2 \le \sum_C W(C).
\end{equation}
The set of allowable components and their prices can be taken
identical for the two possible source indices at $i$.

\subsection{A single leg with a matrix input}
Let $X$ be an arbitrary matrix on the physical sites and a finite
spectator. If $w_r$ is physical, partial trace over the physical
system gives
\begin{equation}\label{amplified}
 \int\!\left\|\Tr_{\rm phys}\left[(w_r\otimes I)
    (K\otimes I) X (K^*\otimes I)\right]\right\|_1\dd\xi
       \le \|X\|_1 \sum_{C\ {\rm initial}} W(C).
\end{equation}
Indeed partial trace contracts trace norm by duality, and its
pairing with any spectator matrix forces exactly the one odd
physical leg at the end. Now apply Lemma~\ref{resum}. This use
of an unnormalized, possibly non-Hermitian input will be essential
in Section~\ref{oneleg}.

\section{Two ways to count a component}\label{count}

Attach $u>1$ to each horizontal bond and $q^{-1}=e^{v\tau}>1$
to each visited block. Write
\[
            P(C)=W(C)u^{b(C)}q^{-m(C)} .
\]
The first count starts at a final leg. The second count starts at an
edge of the spatial boundary at a specified time. Both use the same
prices on the same components.

\subsection{A prescribed entry}
For an incoming odd vertical edge, suppose the next block has $k$
bonds on $r$ vertices. Then $r\le k+1$. One incident label is
known and the other $2r-1$ have prescribed total parity. This leaves
at most $2^{2r-2}\le4^k$ choices. For $k=0$ the continuation is
forced. On the chain there are at most $k+1$ possible positions
of a block with $k$ edges containing the entry site.

On a graph of maximum degree $\Delta$, there are at most
$(4\Delta)^k$ connected $k$-edge sets containing a prescribed
vertex. Here is an encoding that retains cycles. Order each
vertex's neighbors. Start a depth-first search at the given
vertex. Each time an unused edge of the set is encountered, mark it
and append a child in an ordered tree. Label the edge to this child
by the neighbor number at the parent. Recurse upon first reaching a
new vertex. If the vertex has been seen, leave the new child a leaf.
Every edge occurs once. The tree and the neighbor labels recover
the edge set by following its walks from the root. The tree contour
has $2k$ binary steps, and the labels have at most $\Delta^k$
possibilities.

Put $x=16u\Delta\eta$ on the graph and $z=4u\eta$ on the
chain. The sum of possible weighted prices for a new block is
bounded respectively by
\begin{align}
 q^{-1}\left(e^{-a\tau}+\frac{x}{1-x}\right)
                       &\quad(x<1),\label{gstep}\\
 q^{-1}\left(e^{-a\tau}+\frac{1}{(1-z)^2}-1\right)
                       &\quad(z<1).\label{cstep}
\end{align}
The second line uses $\sum_{k\ge1}(k+1)z^k$.
For deterministic hopping there is a useful refinement of
\eqref{gstep}. At first order on a single edge both site parities
flip. The other label of the entry site is even and the two labels
of the other site differ. Hence there are two choices at first
order and at most four in the remainder. With $\eta=e^{2h\tau}-1$
the refined single-step bound is
\begin{equation}\label{detstep}
 q^{-1}\left(e^{-a\tau}
        +4u\Delta(e^{2h\tau}-1-h\tau)+\frac{x^2}{1-x}\right).
\end{equation}

\begin{lemma}\label{tree}
If the applicable bound \eqref{gstep}, \eqref{cstep} or
\eqref{detstep} is at most one, the sum of $P(C)$ over all
components with a specified final leg is at most one.
The same bound applies to the product of remaining prices for
completions of any consistent partial exploration.
\end{lemma}
\begin{proof}
Keep an ordered queue of pending odd edges, initially the specified
leg. An edge already matched, or one leading out to a time boundary,
requires no new choice. Otherwise choose the entire next block and
its incident labels. Reject conflicts with previously specified
labels, overlapping blocks, or inconsistent edges. Enqueue the new
pending edges in fixed order. Every complete component has a unique
history, and no complete history strictly extends another. This
remains true when different branches meet. There are at most $LM$
new-block steps. Backward induction on the available steps gives
the bound, since a finished history costs one to complete and the
sum of the prices of the next choices is at most one.
\end{proof}

\subsection{Choice of parameters}\label{params}
For \eqref{static} take any $u>1$ with $4u\Delta h<a$, then take
$0<v<a-4u\Delta h$. The expression in \eqref{detstep} is
\[
                1+(v-a+4u\Delta h)\tau+O(\tau^2).
\]
Choose and fix $\tau>0$ small enough that the bound is below one,
$x<1$ and $q^{-1}\le21/20$. The chain uses $\Delta=2$.

Under \eqref{white} take $\tau=2/a$, $R=64\Delta$,
$u=q^{-1}=21/20$, $v=(a/2)\log(21/20)$. Then
$(2Rh+2R^2\nu)\tau\le1/2$ and
\[
 x\le \frac{16(21/20)\Delta e^{1/2}}{64\Delta-1}<\frac49 .
\]
Using $e^{-2}<1/7$ and $e^{1/2}<5/3$, \eqref{gstep} is less
than $(21/20)(1/7+4/5)=99/100$. Under the second bound
in \eqref{chainrates} use $R=32$ and the same $\tau,u,v$.
Now $z<7/31$ and \eqref{cstep} is less than
$(21/20)(1/7+(31/24)^2-1)=3271/3840$.

For general time use $M=\lfloor t/\tau\rfloor$ full layers at
the end of the interval. Put
\begin{equation}\label{temp}
       T=q^M\le\tfrac{21}{20}e^{-vt}.
\end{equation}
For states, condition on the earlier fraction of the first
interval. For a general matrix input apply its instrument first
and integrate the input trace norm to the remaining layers.
This costs at most the original trace norm.

\begin{proof}[Proof of Theorem~\ref{coherence} and its graph extension]
Every contributing component has
$W(C)\le P(C)\max\{u^{-d(i,j)},T\}$ by the endpoint alternatives.
For one odd site we have $W(C)\le P(C)T$. Apply
Lemma~\ref{resum}, the Born cancellation \eqref{born}, and
Lemma~\ref{tree}. For $M=0$ use trace-norm contraction directly.
In particular the right-hand side of \eqref{amplified} is bounded
by $T\|X\|_1$. This last assertion for $M=0$ also follows from
contraction.
\end{proof}

For initial occupation-basis vectors an odd projection at the
bottom annihilates the input density matrix. We include any
initial fractional layer in the expansion. A visited singleton in
that layer would require an odd bottom edge, so we can omit it.
For other blocks the same prices are upper bounds since the
fractional layer is shorter. We can keep $q^{-1}$ for every visit
including visits to this first layer. In this case take $T=0$
in the correlation and entropy estimates for that state. At
$t=0$ this conclusion follows directly. The bound for arbitrary
matrix inputs always uses \eqref{temp}.

\subsection{A prescribed crossing}\label{boundary}
Set $d_i=d(i,A^c)$ and $D_i=u^{-d_i}$, taking $D_i=0$ when
there is no reachable site of $A^c$. For either source row at $i$,
\eqref{rowprice} and Lemma~\ref{tree} yield
\begin{equation}\label{maxrow}
            \E_\rho\|x\|_2\le\max\{D_i,T\}.
\end{equation}
On the chain this will suffice. On general graphs the following
summed estimate avoids a shell-volume loss at order one half and
above.

\begin{lemma}\label{charge}
Use the graph parameters. There are numbers $b_i\ge0$ depending
only on the allowed components such that for either row at $i$
\begin{equation}\label{chargeformula}
 \E_\rho\|x\|_2\le D_i b_i+T,\qquad
 \sum_{i\in A} b_i\le B|\partial A|,\qquad
 B=\frac{2x}{(1-x)(1-q)} .
\end{equation}
\end{lemma}
\begin{proof}
Sum $u^{d_i}W(C)$ over closed components with exactly two final
legs, one at $i$ and the other outside $A$. Use this as $b_i$,
with zero for the empty sum. The initial terms have total cost
at most $T$. For $M=0$ and a general input simply take $b_i=0$.
A component in the sum identifies $i$ uniquely from the labels
of its two final legs. The choice of a Majorana coordinate at
that site adds no label.

Assign each such component to one horizontal boundary bond it uses
and to the layer of that use, breaking ties by a fixed order.
Number layers from the top, starting at one. For fixed bond and
layer $\ell$, explore first the block containing the bond. Its
position count is bounded by that for one prescribed endpoint of
this bond. We can use either endpoint fixed in advance, even
when the component approaches that bond from the other direction.
There are at most $2^{2r-1}$ labelings with even total parity.
This costs an extra factor of two compared to a prescribed
vertical entry. For the deterministic split we can sum both
term prices at this first block, even allowing all labelings for
both. The sum of first prices is at most $2q^{-1}x/(1-x)$.
By Lemma~\ref{tree} the remaining choices cost at most one in
total. Every counted component reaches a final leg, hence
$m(C)\ge\ell$, and it has $b(C)\ge d_i$. Thus
$u^{d_i}W(C)\le q^\ell P(C)$. Sum over $\ell\ge1$ and over
the boundary bonds to obtain \eqref{chargeformula}.
\end{proof}

\section{Entropy of a Gaussian trajectory}\label{gauss}

For Gaussian inputs the size of a covariance row
controls entropy without any factor for the length of the row. We include mixed states since a
volume contribution from the initial entropy must be retained
at finite times.

With the Majoranas of Section~\ref{rowtest} put
\[
     C_{rs}=\tfrac12\Tr(\rho\, w_r w_s),\qquad
     \Gamma_{rs}=\tfrac i2\Tr(\rho [w_r,w_s]),
     \qquad C=(I-i\Gamma)/2 .
\]
We use even Gaussian states, whose odd moments vanish and whose
even moments are given by Wick's rule. The real skew matrix
$\Gamma$ has two-dimensional normal blocks with singular values
in $[0,1]$. In the corresponding Majorana coordinates the state
is a product of single-mode states with occupations
$(1\pm s)/2$ for those singular values $s$. Indeed the product
has the specified second moments and satisfies Wick's rule,
which determines all coefficients in the Majorana monomial
basis. Thus $C$ is a projection for a pure Gaussian state.
For a subsystem $A$ of modes, $C_A$ denotes compression to its
Majorana indices. Restriction preserves Wick's rule, giving
\begin{equation}\label{entropy}
 S_\alpha(\rho_A)=\tfrac12\Tr h_\alpha(C_A),\qquad
 h_\alpha(x)=\frac{\log(x^\alpha+(1-x)^\alpha)}{1-\alpha},
\end{equation}
with the continuous convention at $\alpha=1$.

Every such input admits a pure Gaussian purification on $L$
additional modes. For example the real skew extension
\[
       \begin{pmatrix}
         \Gamma & (I+\Gamma^2)^{1/2}\\
         -(I+\Gamma^2)^{1/2} & -\Gamma
       \end{pmatrix}
\]
squares to $-I$. The normal form gives the desired state.
Order the additional modes after the physical ones.

For a record of positive weight the conditional evolution on the
purification remains pure and Gaussian. Quadratic unitaries,
exponentials of number operators and occupation projections
preserve pure Gaussian vectors up to normalization
\cite{Bravyi}. To see the continuous-time step, approximate
\eqref{sde} by products of the deterministic Hamiltonian
exponentials, the unitaries $\exp(-i B_{ek}\Delta W_{ek})$
and the diagonal exponentials with entries $k_\pm$ from
Section~\ref{law}. Split at clock rings and insert the exact
projections. The linear and mean quadratic terms give precisely
\eqref{sde}. For piecewise constant coefficients, the centered
quadratic errors have mean square $O((\Delta t)^2)$ per step
and mean errors are $O((\Delta t)^2)$, by Gaussian moments.
The products converge in mean square by the usual Euler
estimate for linear It\^o equations. Subtract the Euler recursion,
use independence of the increments, and bound the one-step
mean-square error by $(1+C_0\Delta t)$ times the previous
error plus $C_1(\Delta t)^2$ on any fixed finite time interval.
For bounded measurable coefficients first approximate in $L^2$
in time by bounded step functions. The It\^o isometry and
Gronwall give the same limit. Work conditional on the finitely
many rings and their labels and pass to an almost sure
subsequence. Wick identities are closed after normalization
at every nonzero limiting vector. Since the physical evolution
is even, the ancillary identity used here is the ordinary
identity on the last $L$ sites in occupation order.

\subsection{From row norms to the cut}
Set
\[
 \delta=\min(1,2\alpha),\qquad
 D_\alpha=
 \begin{cases}
   2,&\alpha\ge1/2,\\
   2^\alpha/(1-\alpha),&0<\alpha<1/2 ,
 \end{cases}
 \qquad K_\alpha=2^{-\delta}D_\alpha .
\]
The binary entropy in \eqref{entropy} satisfies
$h_\alpha(y)\le D_\alpha[y(1-y)]^{\delta/2}$.
For $\alpha\ge1/2$ use
$h_\alpha(y)\le h_{1/2}(y)=\log(1+2\sqrt{y(1-y)})$.
For $\alpha<1/2$ take $y\le1/2$ by symmetry, use
$\log(1+y^\alpha)\le y^\alpha$ and $y\le2y(1-y)$.
We use monotonicity in the order also for general density
matrices. It follows from convexity of
$s\mapsto\log\sum_{p_j>0}p_j^s$ for eigenvalues $p_j$, by taking
secant slopes from $s=1$.

On the pure Gaussian extension let $B'$ denote the complement of
$A$, including the reference modes. For each Majorana index $r$
in $A$ write $x_r$ for the row of Section~\ref{rowtest} with
all indices in $B'$ as targets. Since $C^2=C$,
\[
   C_A(I-C_A)=C_{AB'}C_{AB'}^*,\qquad
   [C_A(I-C_A)]_{rr}=\tfrac14\|x_r\|_2^2 .
\]
For a positive matrix $M$ and $0<p\le1$,
$\Tr M^p\le\sum_r M_{rr}^p$. Indeed each diagonal entry is a
convex combination of eigenvalues with weights given by the squared
moduli of the diagonalizing unitary, and the column sums of these
weights are one. Hence, summing over the $2|A|$ indices,
\begin{equation}\label{entry}
         S_\alpha(\rho_A)
          \le\frac{K_\alpha}{2}\sum_{r\text{ in }A}
                              \|x_r\|_2^\delta .
\end{equation}
We keep each Euclidean norm intact when taking expectations.

\begin{proof}[Gaussian part of Theorems~\ref{area} and~\ref{graphs}]
Define
\begin{equation}\label{spatial}
 \Bnd_\delta(A)=
 \begin{cases}
  |\partial A|/(u^\delta-1), &\text{chain},\\[2pt]
  B|\partial A|, &\text{graph},\ \delta=1,\\[2pt]
  \delta B|\partial A|+
   (1-\delta)\displaystyle\sum_{i\in A} D_i^{\delta/(1-\delta)},
                        &\text{graph},\ 0<\delta<1 .
 \end{cases}
\end{equation}
We prove the explicit estimate
\begin{equation}\label{clean}
 \E_\rho S_\alpha((\rho_t)_A)
       \le K_\alpha\bigl(\Bnd_\delta(A)+|A|T^\delta\bigr).
\end{equation}
Apply Jensen's inequality to each row in \eqref{entry}. On the
chain \eqref{maxrow} bounds the resulting power by
$D_i^\delta+T^\delta$. Assign each site of finite $d_i$ to the
first crossing on a shortest route to the complement. For each
crossing there is at most one assigned site at each distance
$1,2,\ldots$, on the $A$ side. The geometric sum gives the first
line of \eqref{spatial}.

On the graph use \eqref{chargeformula}. At $\delta=1$ the bound
uses only $D_i\le1$. For $\delta<1$ we have
\[
 (D_i b_i+T)^\delta
   \le (D_i b_i)^\delta+T^\delta
   \le \delta b_i+(1-\delta)D_i^{\delta/(1-\delta)}+T^\delta
\]
by subadditivity and weighted arithmetic-geometric mean. Summing
over the two rows at each site proves \eqref{clean}. In a subgraph
of the cubic lattice of dimension $d$, sites assigned to a crossing
at distance $n$ lie in a box with at most $(2n+1)^d$ sites.
This proves \eqref{shellsum} by geometric summation against a
polynomial. On any graph of the given degree the corresponding
count is at most $(\Delta-1)^{n-1}$ for $n>1$, and one for $n=1$,
so $u^{\delta/(1-\delta)}>\Delta-1$ also suffices.
If $A$ is the whole system there is no crossing and all $D_i=0$.
The claims follow using \eqref{temp} or the occupation-input
argument after Lemma~\ref{tree}.
\end{proof}

\section{Transport in two copies}\label{doubled}

Here is a reason to use two copies of \emph{the same} record.
Swapping a subsystem between two copies of a vector produces a
matrix whose trace norm measures its order-$1/2$ entropy. We can
implement the swap, up to a parity phase, by commuting rotations.
If all final legs of a closed component are swapped, those rotations
cancel. With a real exponential in place of a rotation the same
calculation gives information about much smaller eigenvalues.

\subsection{The conserved operator}
Vectorize a matrix $X$ as $\sum_{ij}X_{ij}|i\rangle\otimes|j\rangle$.
Write $\|\cdot\|_\pi$ for its trace norm, the sum of Schmidt
coefficients between copies. Each copy may contain its own
spectator. In particular a product vector has norm equal to the
product of its two Hilbert norms. Act by $K\otimes K$, which
corresponds to $X\mapsto KXK^{\mathsf T}$. The map on the right
of $X$ is now the adjoint of $\bar K$. The rank-one argument of
Section~\ref{law} applies unchanged. So do the estimates for mixed
differences, including the split on a single deterministic edge.
In the Cauchy argument use $K_z\otimes K_z$ and the squared-norm
bound on each factor. The first-order generator is now
$-i(H_e\otimes I+I\otimes H_e)$, which again flips the two labels.
The projections are $(I\pm Z_j\otimes Z_j)/2$.

Use the two-copy operator of Bravyi \cite[Lemma~1]{Bravyi},
\[
 G_j=w_{2j-1}\otimes w_{2j-1}+w_{2j}\otimes w_{2j},\qquad
 G_D=\sum_{j\in D}G_j,\qquad G=G_{\{1,\ldots,L\}} .
\]
These summands commute, including the two terms at each site.
On an even label $G_j$ vanishes. On an odd label it equals
$2w_{2j-1}\otimes w_{2j-1}$. Indeed
$w_{2j}=i w_{2j-1} Z_j$. The operators preserve all the labels.
A quadratic exponential $K$ on a set $D$ satisfies
\begin{equation}\label{conserve}
   (K\otimes K)G_D=G_D(K\otimes K)
\end{equation}
and commutes in two copies with every $G_j$ off $D$. For the
first assertion, conjugation acts on the Majoranas in $D$ by a
complex orthogonal matrix, by the commutator rule and the
anticommutators. This also follows by differentiating on
quadratic generators. The second assertion uses evenness.
The identity extends by limits to occupation projections and
the continuous evolution of Section~\ref{gauss}, hence by linearity
to mixed differences and their first derivatives. It holds for
each block separately. Orthogonal changes of all Majoranas also
preserve $G$.

Tarabunga \cite[Secs.~III--IV]{Bell} uses the spectrum of this
operator to study fermionic non-Gaussianity by Bell sampling.
Leone and Bittel \cite{LB} study a related pure-state monotone
based on the Frobenius norm of the covariance. Here the needed
information is spatial. The generator restricted to a single block
moves through its recorded evolution by \eqref{conserve}, even if
the sites of that block change from layer to layer.

\begin{lemma}[Marking components]\label{mark}
In the two-copy expansion consider $e^{zG_A}$ at the final time,
where $z$ is real or purely imaginary. At a component $C$ write
$F_C$ for its final odd sites. Its mark is
\[
                  e^{z G_{F_C\cap A}}-I .
\]
The expansion is a sum over families of distinct compatible
marked components, including the empty family. Once the marked
components have been fixed, everything else sums to the exterior
instrument as in Lemma~\ref{resum}. A mark on a component with
$F_C\subset A$ can be moved to any interface, replacing $F_C$ by
the set of odd edges of $C$ there. In particular such a mark
vanishes if an interface has no edges of $C$.

Suppose that at a chosen position each mark can be applied at
cost $l(C)$ in $\|\cdot\|_\pi$ on its prescribed labels. Then,
for a vector $X$ in the two copies,
\begin{equation}\label{marked}
 \int\|e^{z G_A}(K\otimes K)X\|_\pi\,\dd\xi
      \le\|X\|_\pi\exp\left(\sum_C l(C)W(C)\right).
\end{equation}
Components with vanishing mark have zero cost.
\end{lemma}

\begin{proof}
With all layer and parity labels fixed, $e^{zG_A}$ is the product
over components of the identity plus the displayed mark.
Expanding this product selects the family. Compatibility means the
components can occur together in one labeled term. Their visited
blocks are disjoint and every label touching any of them is fixed.
Thus the remaining labels can be summed freely. This is the
exterior summation of Lemma~\ref{resum} for the union of the
visited cells. Terms that vanish at other blocks can be included
in the sum.

For a full mark, apply \eqref{conserve} at all blocks of $C$ in
one layer. The even labels contribute zero to the generator.
Its sum at the upper odd sites therefore passes to its sum at
the lower odd sites. The same holds for the exponential minus
the identity. Other blocks commute with this operation, even
when their sites intervene in the occupation ordering. Marks
from different components commute at common interfaces. This
proves the movement assertion one layer at a time.

On any prescribed odd set the local operators used by a mark
are products of unitaries in the two copies or linear combinations
of such products. We can bound their norm at the chosen interface
without reinserting any parity projections. In particular they
preserve every label. A singleton cost in \eqref{isolated} uses
its lower odd projection. If a mark intervenes there, the lower
label is still odd and the singleton has the same bound on that
subspace. Equivalently extend each $G_j$ on a prescribed odd label
by $2w_{2j-1}\otimes w_{2j-1}$ on the full space and commute the
projections past this extension. Tensoring within each layer and
composing between layers gives the product of $l(C)W(C)$ over
the family. Dropping incompatibilities bounds the sum by
$\prod_C(1+l(C)W(C))$, giving \eqref{marked}. When only complete
layers at the end are used, the earlier evolution contracts the
integrated norm, as in the argument for \eqref{temp}.
\end{proof}

\subsection{An exponential moment of the entropy}\label{swap}

Use the following constant for a prescribed boundary crossing:
\begin{equation}\label{bdryprice}
 B_*=
 \begin{cases}
  2z/((1-z)^2(1-q)),&\text{when using \eqref{cstep}},\\[2pt]
  2x/((1-x)(1-q)),&\text{when using \eqref{gstep} or \eqref{detstep}} .
 \end{cases}
\end{equation}
Here $z=4u\eta$ again denotes the chain parameter.

\begin{proposition}\label{expent}
For any initial density matrix and $\alpha\ge1/2$,
\begin{equation}\label{moment}
 \E_\rho \exp S_\alpha((\rho_t)_A)
       \le \exp\big(2 B_*|\partial A|+2|A|T\big).
\end{equation}
For occupation-basis vectors one may use $T=0$.
\end{proposition}
\begin{proof}
First assume the density matrix commutes with total parity.
Purify it to a unit vector $\Psi$ of fixed even parity by giving
the spectator the corresponding parity in an eigenbasis of the
input. Put the modes of $A$ first. The normalized output vector
$\Phi$ on a record has the same total parity.

Let $R_A=e^{i\pi G_A/4}$. On two occupation strings it exchanges
their $A$ parts. To compute its phase, consider the $d$ positions
in $A$ at which the two strings differ. Each contributes $i$ for
the flip, times the sign of the number of preceding differences
from its two parity strings. The total phase is
$i^d(-1)^{d(d-1)/2}$, equal to $1$ for even $d$ and $i$ for odd
$d$. This is a local phase on the first copy \emph{after} the
exchange, since its new parity is $(-1)^d$. It leaves the Schmidt
coefficients between copies unchanged.

If $\Phi$ has Schmidt coefficients $s_i$ across the cut of $A$
against everything else, its two copies after the ordinary exchange
have coefficients $s_i s_j$ across the copies. Consequently
\[
       \|R_A(\Phi\otimes\Phi)\|_\pi
             =(\textstyle\sum_i s_i)^2=\exp S_{1/2}((\rho_t)_A).
\]
Each unnormalized vector contributes $\sqrt p$ with
$p=\Tr K\rho K^*$, so the record integral on the left of
\eqref{marked} for $X=\Psi\otimes\Psi$ is exactly the desired
physical expectation at order $1/2$.

On prescribed odd labels the rotation is a product of flips
times a phase, hence a mark costs at most two. Initial components
with a final leg in $A$ have total weight at most $|A|T$ by
Lemma~\ref{tree}. A closed component with nonzero mark must have
a final leg on each side of the cut. Charge it to one crossing
and one layer exactly as in Lemma~\ref{charge}. That proof
with the factor $u^{d_i}$ omitted counts each such component
once regardless of the number of final legs. On the chain a
block of $k$ edges containing a specified bond has at most
$k$ positions. Its first-step sum over $k\ge1$ is at most
$2q^{-1}\sum_{k\ge1}k z^k=2q^{-1}z/(1-z)^2$. Summation over
layers gives \eqref{bdryprice}. Apply \eqref{marked} and
monotonicity in the order. When $M=0$ use $S_{1/2}\le |A|\log2$
directly. For occupation-basis inputs the argument with the
initial fractional layer still works since the two input strings
coincide.

Finally average an arbitrary input with its total parity conjugate.
All $K$ commute with total parity, so this keeps $p$ unchanged.
The reduced output becomes the average with its conjugate by
$Z_A=\prod_{i\in A} Z_i$. Concavity and unitary invariance of
$\Tr\sqrt{\cdot}$ show that the order-$1/2$ entropy can only
increase. This proves the bound for every input.
\end{proof}

In particular for $s\ge0$, the probability of exceeding
$2 B_*|\partial A|+2|A|T+s$ at order $1/2$ or above is at most
$e^{-s}$. The estimate concerns the conditional state itself,
including the randomness of its normalization.

\subsection{A real exponential and the thinnest interface}

Let
\begin{equation}\label{scale}
 \lambda=\min\{\log u,v\tau\}>0,\qquad
 \theta=M\lambda/4,\qquad r=e^{-M\lambda/6}.
\end{equation}
In particular $e^{-2\theta}=r^3$ and $0<r\le1$.

\begin{lemma}\label{boost}
For any two unit vectors $\Psi,\Theta$, including spectators,
\begin{equation}\label{realcost}
 \int\|e^{\pm\theta G}(K\otimes K)(\Psi\otimes\Theta)\|_\pi\,\dd\xi
                    \le \exp(2Lr^3).
\end{equation}
\end{lemma}
\begin{proof}
Take $A$ to be the whole system. For each marked component let $d$
be the minimum number of its odd edges at any of the $M+1$
interfaces. By Lemma~\ref{mark} we need only $d\ge1$, and can put
the mark at a minimizing interface. There, each local exponential
is the sum of $\cosh(2\theta)$ times the identity and $\pm\sinh(2\theta)$
times a product of unitaries. The cost of the mark is at most
$2e^{2\theta d}$.

In every layer at least $d$ sites are visited. A visited block
with $k$ edges has at most $1+k$ sites, whence
$m(C)+b(C)\ge Md$. It follows that
\[
   2e^{2\theta d} W(C)
     \le 2P(C)e^{(2\theta-M\lambda)d}
     \le 2P(C)r^3 .
\]
Sum over the possible final legs using Lemma~\ref{tree}, and
then use \eqref{marked}. For $M=0$ we have $\theta=0$ and integrated
contraction suffices.
\end{proof}

The minimum over interfaces matters here. A component may have
many legs at the top and just one at an earlier time. Charging a
large real exponential for every top leg would lose the decay
from visiting many layers.

\section{A filter on individual modes}\label{nong}

At orders below one half the sum of Schmidt coefficients leaves
too much freedom in the tail of the spectrum. To see what has to
be controlled, consider singular values $1$ and $n$ copies of
$1/n$, with an overall normalization to unit Euclidean norm.
Their sum stays bounded while the sum of their $2\alpha$ powers
diverges for $\alpha<1/2$. We will use \eqref{realcost} to
bound an exponential moment of the number of occupied modes in
a basis chosen from the record operator itself.

\subsection{Normal form, including projections}
Call a unitary a change of Majorana basis if its conjugation on the
Majoranas is a real orthogonal transformation. Both orientations
are allowed. Plane rotations are implemented by exponentiating
multiples of $w_a w_b$, $a\ne b$, and conjugation by one Majorana
has negative determinant.

\begin{lemma}\label{form}
Almost everywhere on the records with $K\ne0$ there are changes
of Majorana basis $U,V$, numbers $0\le r_j\le1$ and a scalar
$s=\|K\|_\infty$ such that
\begin{equation}\label{svd}
 K=s U D V^*,\qquad D=\prod_{j=1}^L(1-n_j+r_j n_j).
\end{equation}
These choices may be made measurably.
\end{lemma}

\begin{proof}
Start with a product of invertible quadratic exponentials.
Conjugation by each factor and its adjoint preserves the complex span
of the Majoranas, by the commutator rule for quadratics. Put
$B=K^*K$. On matrices with the Hilbert--Schmidt inner product,
$X\mapsto BXB^{-1}$ is positive definite and self-adjoint.
Its logarithm is $X\mapsto[\log B,X]$, as is seen in the matrix
units of an eigenbasis of $B$. The logarithm still preserves the
Majorana span by finite-dimensional spectral calculus.

The matrix of $[\log B,\cdot]$ on that span is purely imaginary by
taking adjoints, and skew-symmetric by differentiating the
anticommutators. It is the commutator of a self-adjoint quadratic
with the Majoranas. Indeed
$[w_a w_b,w_c]=2(\delta_{bc}w_a-\delta_{ac}w_b)$ for $a\ne b$.
The remaining part of $\log B$ commutes with every Majorana and
is scalar since the monomials span the full matrix algebra.
An orthogonal normal form of the associated real skew matrix,
with signs chosen so the vacuum has the highest eigenvalue, gives
$B^{1/2}=sVDV^*$. The polar unitary $KB^{-1/2}$ also preserves
the Majorana span, so $U=KB^{-1/2}V$ works.

Each occupation projection is a limit of invertible quadratic
exponentials, for example $1-n_j=\lim_{b\to\infty}e^{-b n_j}$.
The product approximation in Section~\ref{gauss} therefore puts
$K$ almost surely in the closure of the products just considered.
The unitaries preserving the Majorana span form a compact set,
and $[0,1]^L$ is compact. This proves \eqref{svd} by passage to
a subsequence. To make the choice measurable, use nested finite
closed covers of the compact parameter space with diameters
tending to zero. Within each chosen set take the first child whose
continuous image under $(U,V,r)\mapsto UDV^*$ contains $K/s$.
Each test is membership in a compact set. The selected sets
shrink to a measurable choice.
\end{proof}

Write $p=\Tr K\rho K^*$ and use only $p>0$ under $\PP_\rho$.
For $J\subset\{1,\ldots,L\}$ let $|J\rangle$ have exactly the
occupations in $J$. Put
\[
 p_J=\langle J|U^*\rho_t U|J\rangle,\qquad
 N=\sum_J |J|p_J,\qquad P=U|\varnothing\rangle
                         \langle\varnothing|U^* .
\]
Thus $N$ counts the expected excitations above a pure Gaussian
state chosen from $K$ alone. The state can depend on the entire
record. Even at a degeneracy any choice given by Lemma~\ref{form}
will do.

\subsection{Exponential control of occupied modes}

A small probability of many excitations could still contribute a
large entropy at low order. We control all the occupation
probabilities at once. The following is a physical expectation
for the given input $\rho$, including when its rank is one.

\begin{proposition}\label{occupations}
With $r,\theta$ as in \eqref{scale},
\begin{equation}\label{genfn}
       \E_\rho \sum_J p_J(1+r^{-1})^{|J|}
                   \le e^{6Lr},\qquad \E_\rho N\le 9Lr .
\end{equation}
\end{proposition}

\begin{proof}
Purify $\rho$ to $\Psi$ and suppress identities on the spectator.
For $J$ a subset of the modes, put
\[
 \pi_J=\sum_{B\supset J}p_B,\qquad
 A_J=V\left(\prod_{j\in J}^{\longrightarrow} c_j\right)V^*,
 \qquad \psi=K\Psi,\qquad \varphi_J=K A_J\Psi ,
\]
using increasing index order for all products. The second vector
is obtained by emptying the modes in $J$ \emph{before} applying
the filter in \eqref{svd}. For example, a term with input
occupations $B\supset J$ now pays the singular ratios on
$B\setminus J$ alone. The resulting sets $B\setminus J$ are
distinct. Thus, in the output basis $U$, these modes are empty
in $\varphi_J$ and
\begin{equation}\label{empty}
             \|\varphi_J\|^2\ge p\pi_J.
\end{equation}
This uses no division by a singular ratio.

We first show the recordwise estimate, with Hilbert norms,
\begin{equation}\label{compareboost}
  p\pi_J\,c^{|J|}
    \le \tfrac12\sum_{\pm}
              \|e^{\pm\theta G}(\psi\otimes\varphi_J)\|_2,
       \qquad c=\sqrt{\cosh(4\theta)} .
\end{equation}
Pass to coordinates given by $U$ in both copies, which leaves
$G$ invariant. To evaluate the squared norm on the right we need
$e^{\pm 2\theta G}$ between vectors with $J$ empty in the second
copy. At site $j\in J$ its local factor compresses to
\[
                      (1-n_j)+\cosh(4\theta)n_j
\]
on the first copy. The odd power of the flip drops out since
it would fill the second site. A product of flips at distinct
sites of $J$ also drops out, and the remaining exponential
$e^{\pm2\theta G_{J^c}}$ preserves both occupation labels at
each site of $J$. Keep just the positive contribution with
$J$ fully occupied in the first copy. Calling this projection
of the two-copy vector $Y$, we have
\[
 \|e^{\pm\theta G}(\psi\otimes\varphi_J)\|_2^2
       \ge c^{2|J|}\|e^{\pm\theta G_{J^c}}Y\|_2^2,\qquad
 \|Y\|_2^2=p\pi_J\|\varphi_J\|^2 .
\]
The product of the two norms involving $Y$ is at least
$\|Y\|_2^2$ by Cauchy--Schwarz, since the two positive
exponentials are inverse to each other. Taking the arithmetic
mean and using \eqref{empty} proves \eqref{compareboost}.

The operator $A_J$ depends on the record, while \eqref{realcost}
requires fixed input vectors. For $k=|J|$ expand
$A_J=\sum_{|I|=k} a_{JI}w_I$ in ordered words of $k$ distinct
Majoranas. There are no lower degrees. The factors are mutually
anticommuting linear forms, so their product equals its
antisymmetrization, which cancels all repeated indices. Each
coefficient has absolute value at most one by orthonormality of
the words for normalized trace and $\|A_J\|_\infty\le1$.

Let $Y_I$ be the mean over the two signs of the $\pi$-norms in
\eqref{realcost} for $\Theta=w_I\Psi$, evaluated before
integration, and set $Y_*=\sum_I r^{|I|} Y_I$. Since the Hilbert
norm is bounded by the $\pi$-norm, \eqref{compareboost} gives
\[
    p\pi_J c^k\le\sum_{|I|=k} Y_I\le r^{-k}Y_*,
    \qquad \int Y_*\,\dd\xi\le (1+r)^{2L}e^{2Lr^3}.
\]
Summing over $J$ now gives
\begin{align*}
 \E_\rho \sum_B p_B(1+r^{-1})^{|B|}
   &=\E_\rho \sum_J r^{-|J|}\pi_J\\
   &\le (1+1/(c r^2))^L(1+r)^{2L}e^{2Lr^3}\le e^{6Lr}.
\end{align*}
Indeed $c\ge e^{2\theta}/\sqrt2=r^{-3}/\sqrt2$.
Jensen's inequality under the joint law of the record and $B$
gives $\E_\rho N\le6Lr/\log(1+r^{-1})\le 9Lr$.
\end{proof}

\subsection{Row estimates under the original law}
Suppose $\E_\rho N\le L\varepsilon$ for a positive
$\varepsilon$. We will also use this implication with a
different value of $\varepsilon$ in Section~\ref{oneleg}.

For any density matrix the covariance $\Gamma$ is a real skew
contraction. Indeed $(I-i\Gamma)/2$ is positive by the Gram
representation $\tfrac12\Tr(\rho w_r w_s)$, and its complex
conjugate is its complement. The covariance $\Gamma^P$ of $P$ is
orthogonal. In the $U$ basis the diagonal two-dimensional block
of $\Gamma$ is the corresponding vacuum block times
$1-2\Tr(\rho_t U n_j U^*)$. Consequently
\[
 \langle\Gamma,\Gamma^P\rangle_{\Frob}=2L-4N,\qquad
 \|\Gamma-\Gamma^P\|_{\Frob}^2\le8N .
\]
Write $x_r^P$ for the rows tested across the physical cut on $P$ and
$x_r$ for those on the actual output. The squared lengths of all
their differences sum to at most $8N$.
Take $\beta=\min(\alpha,1/2)$, so $\delta=2\beta$. By
\eqref{entry}, the triangle inequality and subadditivity of the
$\delta$ power,
\begin{align}
 \E_\rho S_\beta(P_A)
 &\le \frac{K_\beta}{2}\sum_{r\text{ in }A}\E_\rho\|x_r\|_2^\delta
       +\frac{K_\beta}{2}(2|A|)^{1-\beta}(8L\varepsilon)^\beta
                                                              \nonumber\\
 &\le K_\beta\bigl(\Bnd_\delta(A)+|A|T^\delta\bigr)
               +D_\beta L\varepsilon^\beta.                  \label{proxy}
\end{align}
The first line uses concavity across rows and then across records.
The second uses \eqref{maxrow} or \eqref{chargeformula} for the
actual input, for which no Wick identity was used. This distinction
keeps the probability measure fixed.

\subsection{From occupation weights to Schmidt coefficients}

\begin{lemma}\label{sumvectors}
For $0<\beta\le1/2$ we have
\begin{equation}\label{sumcost}
 S_\beta((\rho_t)_A)\le S_\beta(P_A)+
  \frac{1}{1-\beta}\log\left(
                 \sum_J 2^{(1-\beta)|J|}p_J^\beta\right).
\end{equation}
\end{lemma}
\begin{proof}
For a bipartite vector with coefficient matrix $Y$, put
$F_b(Y)=\sum_j s_j(Y)^b$, with $s_j$ the singular values.
For $0<b\le1$, $F_b$ is subadditive.
Here is a short argument. For $t>0$,
\[
  \sum_j\min\{s_j(Y),t\}
      =\inf_Z\{\|Y-Z\|_1+t\rank Z\}.
\]
Truncating the singular value decomposition gives one direction.
For a rank-$k$ approximation, the min--max principle on the
kernel of $Z$ gives $s_{j+k}(Y)\le s_j(Y-Z)$. This gives the
other direction. The infimum is subadditive by adding the two
approximants. For $0<b<1$, integrate against
$b(1-b)t^{b-2}\dd t$ on $(0,\infty)$ to get $F_b$.
For $b=1$ use the trace-norm triangle inequality.

Purify $\rho_t$ by an ordinary auxiliary space on the complement
side of the cut. The vector takes the form
$\sum_J U|J\rangle\otimes\chi_J$, with $\|\chi_J\|^2=p_J$.
For a normalized vector $F_{2\beta}$ equals the trace of the
$\beta$th power of its reduced state. The vector $U|J\rangle$ is
obtained from $U|\varnothing\rangle$ by $|J|$ Majorana flips up to
a sign. In the ordering with $A$ first, each transformed Majorana
can be written
\[
            c\,W_A\otimes I+d\,Z_A\otimes W_{A^c},
       \qquad c,d\ge0,\quad c^2+d^2=1 ,
\]
where $Z_A=\prod_{i\in A}Z_i$ and the nonzero terms involve
normalized real linear combinations of Majoranas on the indicated
side. These are unitaries. This formula follows by separating the
coefficients on the two sets, keeping the parity string for the
second set. A flip thus increases $F_{2\beta}$ by at most the
factor $c^{2\beta}+d^{2\beta}\le 2^{1-\beta}$.
Adding the vectors over $J$ by the same subadditivity, with the
factor $p_J^\beta$ from $\chi_J$, proves \eqref{sumcost}.
\end{proof}

\begin{proof}[Arbitrary-input part of Theorems~\ref{area} and~\ref{graphs}]
Apply \eqref{proxy} with $\varepsilon=9r$. To estimate the
remaining term in \eqref{sumcost} put $z=1+r^{-1}$.
H\"older's inequality with exponents $1/\beta$ and $1/(1-\beta)$
gives
\begin{align*}
 \sum_J 2^{(1-\beta)|J|}p_J^\beta
   &=\sum_J(p_J z^{|J|})^\beta
                     (2z^{-\beta/(1-\beta)})^{(1-\beta)|J|}\\
   &\le\left(\sum_J p_J z^{|J|}\right)^\beta
             (1+2 z^{-\beta/(1-\beta)})^{L(1-\beta)}.
\end{align*}
Take logarithms, divide by $1-\beta$ and average. By Jensen's
inequality and Proposition~\ref{occupations} this costs at most
\[
           \frac{6\beta Lr}{1-\beta}
              +2L z^{-\beta/(1-\beta)}\le 8Lr^\beta .
\]
Thus with $\beta=\min(\alpha,1/2)$ and $\delta=2\beta$,
\begin{equation}\label{twocopy}
 \E_\rho S_\alpha((\rho_t)_A)
  \le K_\beta\bigl(\Bnd_\delta(A)+|A|T^\delta\bigr)
         +(9^\beta D_\beta+8)Lr^\beta .
\end{equation}
The definition of $M$ gives
$r\le e^{\lambda/6}\exp(-\lambda t/(6\tau))$.
This and \eqref{temp} prove \eqref{generalent}. At orders
$\alpha\ge1/2$ Proposition~\ref{expent} gives the sharper regional
estimate and the exponential moment.
\end{proof}

\section{An alternative using a single odd site}\label{oneleg}

The argument with two copies used the whole component expansion.
Here we give a separate criterion for Gaussian instruments for which
only the single-site estimate is available. It also gives control
of the singular ratios themselves. Assume
$\int K^*K\,\dd\xi=I$, the normal form \eqref{svd}, and the
bound \eqref{amplified} with right side $T\|X\|_1$, for some
$0<T\le1$. Use the definitions of $p,p_J,N,P$ from
Section~\ref{nong}.

\begin{proposition}[One-leg transfer]\label{transfer}
For every input density matrix, with $T$ as above,
\begin{equation}\label{totals}
 \E_\rho N\le L\varepsilon,\qquad
 \E_\rho\sum_{j=1}^L r_j\le L\varepsilon,\qquad
 \varepsilon=\min\{1,\sqrt{2L}\,T\}.
\end{equation}
\end{proposition}

\begin{proof}
On one mode $D=\operatorname{diag}(1,r)$, the flip
$w=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$
satisfies $DwDw=rI$. Its two diagonal entries dominate both those
of $rD^2$ and those of $DnD$. This simple identity also works at
$r=0$.

For a Majorana index $a$ of mode $j$, let $U_a=Uw_a U^*$,
$V_a=Vw_a V^*$ and let $D_{\widehat j}$ omit mode $j$ in $D$.
Spectator parity strings cancel in the double flip. Therefore
\begin{equation}\label{flip}
 K^*U_a K V_a=s^2 r_j V D_{\widehat j}^2 V^*
       \ \ge\ r_j K^*K,\qquad
 K^*U_a K V_a\ \ge\ K^*U n_j U^* K .
\end{equation}
Both inequalities are in positive semidefinite order. Since both
Majoranas flip the occupation, the sum
$H=\sum_a\Tr(K^*U_a K V_a\rho)$ dominates each of
$2p\sum_j r_j$ and $2pN$.

Set $m=2L$ and
$M_{ab}=\Tr(w_a K w_b\rho K^*)$. The changes of basis give
$H=\sum_{a,b}Q_{ab} M_{ab}$ for a real orthogonal $m$ by $m$
matrix $Q$, possibly varying with the record. Cauchy--Schwarz on
each row gives $H\le\sum_a(\sum_b |M_{ab}|^2)^{1/2}$.
To integrate this bound, take the auxiliary matrix
\[
     X=\sum_{b=1}^m w_b\rho\otimes |b\rangle\langle1|.
\]
Here $|b\rangle$ is an orthonormal basis of a spectator of dimension
$m$. We have $X^*X=m\rho^2\otimes|1\rangle\langle1|$, hence
$\|X\|_1=\sqrt m$. Partial trace in \eqref{amplified} produces
the column with entries $M_{ab}$ for the chosen row $a$.
Its trace norm is its Euclidean norm, so
\[
        \int H\,\dd\xi\le m\sqrt m\,T.
\]
Dividing by two and using $\dd\PP_\rho=p\,\dd\xi$ proves
\eqref{totals}, with the cap at one following from $N,\sum r_j\le L$.
In particular no estimate on a likelihood ratio between initial
states is required.
\end{proof}

\subsection{A degree bound for the occupation weights}
\begin{lemma}\label{exterior}
Let $q_J=s^2\langle J|V^*\rho V|J\rangle/p$ on records with
$p>0$. Then $p_J=q_J\prod_{j\in J}r_j^2$ and for every $0\le k\le L$
\begin{equation}\label{powmean}
              \E_\rho\sum_{|J|=k}q_J\le\binom{2L}{k}.
\end{equation}
\end{lemma}
\begin{proof}
The identity is immediate from \eqref{svd}. For $J$ with $k$ modes
let $V_J$ be the ordered product of $V_{2j-1}$ for $j\in J$.
This takes $V|J\rangle$ to $V|\varnothing\rangle$ up to a sign.
Since the latter is a top right singular vector,
\[
       p q_J\le\Tr(K V_J\rho V_J^* K^*).
\]
We must account for the dependence of $V_J$ on the record.
Write $w_I$ for ordered Majorana products of degree $k$ indexed
by $k$-subsets of $\{1,\ldots,2L\}$. The coefficients of $V_J$
in the $w_I$ are rows of the $k$th exterior power of the orthogonal
basis change. Indeed the distinct transformed Majoranas
anticommute, so their product equals its antisymmetrization.
Expanding yields the minors of the basis change and eliminates
repeated indices. These rows are orthonormal by Cauchy--Binet.
Applying the resulting contraction to the list of Hilbert--Schmidt
vectors $K w_I\sqrt\rho$ gives, record by record,
\[
   p\sum_{|J|=k} q_J
       \le \sum_{|I|=k}\|K w_I\sqrt\rho\|_{\Frob}^2 .
\]
Each summand integrates to one over the full reference space by
trace preservation and unitarity of $w_I$. Integrate the left side
over $p>0$ only. This also covers $k=0$.
\end{proof}

\begin{proposition}\label{alternative}
Under the hypotheses of this section, for
$\beta=\min(\alpha,1/2)$, $\delta=2\beta$ and $\varepsilon$
as in \eqref{totals}, suppose further that
\[
 \tfrac12\sum_{i\text{ in }A}\E_\rho\|x_i\|_2^\delta\le \mathcal H_A
\]
for the actual output rows across the cut. Then
\[
  \E_\rho S_\alpha((\rho_t)_A)
       \le K_\beta \mathcal H_A +(D_\beta+6)L\varepsilon^\beta.
\]
\end{proposition}
\begin{proof}
Let $\beta=\min(\alpha,1/2)$ and use $\varepsilon$ from
\eqref{totals}. It is positive by hypothesis. Apply H\"older's inequality to the sum in
\eqref{sumcost} with powers $1/\beta$ and $1/(1-\beta)$,
writing $p_J^\beta=(q_J\varepsilon^{|J|})^\beta
  \prod_{j\in J}(r_j^2/\varepsilon)^\beta$.
The excess over $S_\beta(P_A)$ is bounded by
\begin{align}
 &\frac{\beta}{1-\beta}
       \log\left(\sum_J q_J\varepsilon^{|J|}\right)
  +\sum_{j=1}^L
       \log\left(1+2(r_j^2/\varepsilon)^{\beta/(1-\beta)}\right).
                                                        \label{holder}
\end{align}
By Jensen's inequality and \eqref{powmean}, the mean of the first
term is at most
$2L\beta\log(1+\varepsilon)/(1-\beta)
 \le 2L\varepsilon^\beta$.
For $0<b\le1$ and $x\ge0$, $\log(1+x)\le x^b/b$ by integrating
$1/(1+x)\le x^{b-1}$. With $b=1-\beta$, the mean of the other
term is at most
\[
 \frac{2^{1-\beta}}{1-\beta}\varepsilon^{-\beta}
    \E_\rho\sum_j r_j^{2\beta}
       \le 4L\varepsilon^\beta ,
\]
where we used concavity and \eqref{totals}. The logarithms are
integrable since $\sum_J q_J\varepsilon^{|J|}
\ge\varepsilon^L\sum_J p_J=\varepsilon^L$, and the upper bounds
are integrable. Monotonicity in the order and the first line of
\eqref{proxy} give the result.
\end{proof}

For our component expansion $\mathcal H_A=\Bnd_\delta(A)+|A|T^\delta$
works. At fixed rate bounds the factor $L\varepsilon^\beta$ here
can be as large as $2^{\beta/2}L^{1+\beta/2}T^\beta$. The two-copy
argument avoids this extra power of $L$.

\section{An exact one-site comparison}\label{benchmark}

The no-hopping example admits a further check with continuous
readout. Put $\kappa=\gamma\cos^2\phi$. For a maximally mixed input
and no bonds, let $s_\alpha(t)$ be the expected entropy of one
site. The mean entropy of $A$ is $|A|s_\alpha(t)$. With
$\kappa=0$ we found $s_\alpha(t)=e^{-\mu t}\log 2$.
For $\kappa>0$ let $Y$ be a centered normal variable of variance
$\kappa t$. The one-site amplitudes in Section~\ref{law} give
\begin{equation}\label{onesite}
 s_\alpha(t)=e^{-at}\E g_\alpha(Y),\qquad
 g_\alpha(y)=\cosh y\, h_\alpha\left(\frac{e^y}{2\cosh y}\right).
\end{equation}
Indeed a clock ring makes the occupation certain. Given no ring,
the Born density is $e^{-\kappa t/2}\cosh Y$ and the two posterior
weights are proportional to $e^{\pm Y}$. For the corresponding qubit
integral without feedback see \cite[Eqs.~(66)--(69)]{TCW}.

There is a change of asymptotic behavior at exactly the order where
the linear row estimate becomes available. As $t\to\infty$,
\[
 s_\alpha(t)\sim
 \begin{cases}
 \displaystyle
 \frac{e^{-at}}{\sqrt{2\pi\kappa t}}\int_{\R}g_\alpha(y)\,\dd y ,
                     &\alpha>1/2,\\[5pt]
 e^{-at},            &\alpha=1/2,\\[3pt]
 \displaystyle
 \frac{1}{1-\alpha}
       e^{-(\mu+2\alpha(1-\alpha)\kappa)t}, &0<\alpha<1/2 .
 \end{cases}
\]
For the first line the smaller probability is of order
$e^{-2|y|}$. The binary entropy is $O(e^{-2\alpha|y|})$ for
$1/2<\alpha<1$, and $O((1+|y|)e^{-2|y|})$ for $\alpha\ge1$.
Thus $g_\alpha$ is integrable, and dominated convergence applies
after extracting the normalizing factor of the Gaussian density.
At order one half, $g_{1/2}(y)=\cosh y\log(1+1/\cosh y)$ is
bounded by one and tends to one at either infinity. Write
$Y=\sqrt{\kappa t}\,Z$ with $Z$ standard normal and apply
bounded convergence. Below one half set $b=1-2\alpha>0$. By
the small-probability expansion,
$g_\alpha(y)e^{-b|y|}\to1/(2(1-\alpha))$. This ratio is bounded.
By symmetry, integrate first on $Y\ge0$ and complete the square
in the factor $e^{bY}$. The resulting normal variable has mean
$b\kappa t$ and variance $\kappa t$, so its probability of any
fixed left half-line tends to zero. This gives
$\E g_\alpha(Y)\sim e^{b^2\kappa t/2}/(1-\alpha)$, proving the
last line.

\section{A sharper threshold for Brownian hopping}\label{signedprice}

The sufficient rate in \eqref{white} can be lowered to
\begin{equation}\label{improvedgraph}
             a\ge 32\Delta h+512\Delta^2\nu .
\end{equation}
On the chain the second condition in \eqref{chainrates} can be
lowered to
\begin{equation}\label{improvedchain}
             a\ge \frac{105}{2}h+\frac{11025}{8}\nu .
\end{equation}
In either case assume $a>0$. All conclusions in
Theorems~\ref{area}--\ref{graphs} remain valid in their respective
settings, with the same restriction \eqref{shellsum} on a general
graph at orders below one half. We may use
\[
       \tau=\frac1{2a},\qquad u=q^{-1}=\frac{21}{20},\qquad
       v=2a\log(21/20).
\]
We keep the deterministic criteria \eqref{static} and $\nu=0$,
$a>8h$ unchanged.

There are two savings. Even on a single edge the total parity
constraint leaves four choices once an entering leg is specified.
Knowing the parity of the power of that edge reduces the count to
two. On graphs we also sum the weights of connected edge sets
during the exploration, keeping the edges that close cycles.

\subsection{A switch on the part that changes local parity}

At an endpoint $i$ write a noise coefficient on $e=\{i,j\}$ as
\[
  B=D+A,\qquad D=\tfrac12(B+Z_i B Z_i),\qquad
  A=\tfrac12(B-Z_i B Z_i).
\]
The decomposition agrees at the two endpoints since $B$ commutes
with $Z_iZ_j$. Quadraticity makes $D$ a linear combination of the
identity and the two number operators. Use $D+z_e A$ in the
noise and its square in the drift. Treat each deterministic bond
the same way, absorbing its diagonal part into the on-site
Hamiltonian. Its odd part has norm at most $h$. All noise
coordinates are retained even when $z_e=0$.

For an edge set $F$ use switch value 1 on $F$ and 0 elsewhere.
The full set still gives the actual instrument. The alternating
sum \eqref{mobius} and its inversion are unchanged as algebraic
identities. For a fixed difference on $F$, condition on the
noises of edges outside $F$. Their diagonal Hamiltonians commute.
In the Stratonovich equation their product of phase rotations
is a scalar times a product of on-site number rotations. Passing
to the frame given by this product removes those Hamiltonians.
The independent remaining Brownian motions have zero cross
variation with the phase rotations. In the rotated frame each
remaining coefficient is conjugated by the rotation at the
current time. Conditional on the removed paths, these are bounded
measurable coefficients with the same norm and local parity
properties. All occupation measurements commute with the
rotation. The final rotation factors over blocks and preserves
the record norm.

This conditioning also applies to the exterior summation.
For a prescribed family, first sum all free horizontal choices
on the unvisited vertices by inclusion--exclusion. The result has
all exterior bonds switched on. Condition only on the noises
of the bonds forced absent, including unchosen chords and unused
bonds between visited and unvisited vertices. The same phase
rotation works for every evaluation of the remaining switches.
It gives the independent block factors and the exterior
instrument in the rotated frame. The estimates below hold
uniformly in the removed paths. We can integrate over them last.
In particular their shared phases introduce no independence
assumption between the two original endpoints.

\subsection{A conditional moment estimate}

Fix a coefficient with $\|B\|_\infty\le b$ and put $L=D+z A$,
$t=\Im z$. Since $D-A=Z_i B Z_i$, the parallelogram law gives
\[
        \|Df\|^2+\|Af\|^2\le b^2\|f\|^2 .
\]
Use the inner product linear in its second argument. The drift of
the squared norm from this coordinate is
\begin{align*}
 \|Lf\|^2-\Re\langle f,L^2f\rangle
   &=2t^2\|Af\|^2-2t\,\Im\langle Df,Af\rangle\\
   &\le (2t^2+\tfrac12)\|Af\|^2+2t^2\|Df\|^2\\
   &\le 2(R^2+\tfrac14)b^2\|f\|^2,\qquad |z|\le R .
\end{align*}
The first inequality follows from $\|Af+2itDf\|^2\ge0$.
This calculation allows both parts of the coefficient to use
the same Brownian increment. For a block of $k>0$ edges write
\[
       c_R=(2Rh+2(R^2+\tfrac14)\nu)\tau .
\]
The conditional moment bound in \eqref{gron} becomes
$e^{kc_R}\|f\|^2$. The same bound on the record norm holds for
both the single-copy and two-copy analytic maps, at every
spectator dimension.

One can keep the complex parameters entirely on a finite mesh.
For the mixed coefficient use, over a step of length $\delta$,
\[
 e^{-\delta^2R^4 b^4/2}
       \left(I-\tfrac12\delta L^2-i L\,\Delta W\right).
\]
Its mean squared norm on $f$, before the scalar factor, is
$\|f\|^2$ plus $\delta$ times the drift displayed above plus
$\delta^2\|L^2 f\|^2/4$. For $R\ge1$ we have
$\|L\|_\infty^2\le 2R^2 b^2$. Thus the scalar factor gives
a squared-norm bound of
$\exp(2\delta(R^2+1/4)b^2)\|f\|^2$ by $1+x\le e^x$.
Use exact deterministic phases and on-site instruments between
these factors. Composition on independent increments adds the
exponents. The sum of the omitted scalar exponents is bounded
by a constant times the mesh size on any fixed finite interval.

For clarity, convergence on the real switches follows by the
same mean-square Euler comparison as in Section~\ref{gauss}.
On a step with bounded constant coefficients the ordered product
differs from the Euler update by a term with conditional mean
$O(\delta^2)$ and conditional second moment $O(\delta^2)$ on
unit vectors. Indeed the terms of order $\delta$ beyond the
Euler update are products of independent centered increments
or centered squares from the on-site exponentials. Higher terms
obey the stated bounds by the Gaussian moments. Comparing with
the exact step gives the same local estimates by the It\^o
isometry and one iteration of the integral equation. In the
squared-error recursion the cross term against the old error
has the same order after $2xy\le\delta x^2+\delta^{-1}y^2$,
since the conditional mean of the local error is $O(\delta^2)$
and the centered update has second moment $O(\delta)$. Iteration
gives an $O(\max\delta)$ mean-square error. Approximate bounded
time-dependent coefficients in $L^2$ by their interval averages,
which preserve the rate bounds by convexity. Gronwall and the
It\^o isometry pass to the given coefficients. One may first
fix the finite clock times, divide at each ring and sum the
outcome labels. The projectors preserve squared norm in this
sum. All required evaluations for the split below lie in the
finite set $\{-1,0,1\}^k$. A common almost sure subsequence there
and Fatou's lemma pass the integrated norm estimates to the
limit. Finally average over the clocks.

\subsection{The signed Cauchy coefficients}

For one coordinate of either analytic map $F$, split its
difference into
\[
   E F=\frac{F(1)+F(-1)}2-F(0),\qquad
   O F=\frac{F(1)-F(-1)}2 .
\]
Their sum is $F(1)-F(0)$. On the circle $z=Re^{i\theta}$,
using angular measure $\dd\theta/(2\pi)$, the Cauchy kernels
of $E$ and $O$ are respectively
\[
       \frac{1}{z^2-1},\qquad \frac{z}{z^2-1}.
\]
Their absolute values are at most $1/(R^2-1)$ and
$R/(R^2-1)$. For a block on $k$ edges let $S$ be the set on
which we choose $O$. Iteration gives an individual price
\[
    w_S=e^{kc_R}\frac{R^{|S|}}{(R^2-1)^k},\qquad
    \sum_S w_S=\left(\frac{e^{c_R}}{R-1}\right)^k .
\]
The two estimates can also be obtained by testing against a
norming trace functional separately at each record and integrating
the scalar Cauchy formula. In either form the bound is uniform
over finite spectators.

Conjugation by $Z_i$ switches the sign of precisely the
incident parameters. In the two-copy action use $Z_i\otimes Z_i$.
The block with sign set $S$ therefore takes input parity
$\epsilon_i\in\{-1,1\}$ to output parity
$\epsilon_i(-1)^{\deg_S(i)}$. Indeed, switching a sign leaves
$E$ invariant and negates $O$. The prescribed sign set fixes
all output labels from all input labels, and conversely.
For a block on $r$ sites and a prescribed odd leg on either
side, at most $2^{r-1}\le2^k$ labelings remain. With no leg
specified the bound is $2^r\le2^{k+1}$. We keep $S$ in the
component data. On every unvisited block both choices sum
back to the unsplit difference. Each selected term is a
linear combination of genuine real-switch maps, so the
transport identity \eqref{conserve} continues to hold for
each of them separately.

\subsection{Weighted connected sets}

Let $U$ be a set of vertices in a finite graph of maximum
degree at most $\Delta$. Denote by $\mathcal F(U)$ the family
of edge sets every nonempty connected component of which
meets $U$. For $y\ge0$ and $A_0\ge1$ we claim
\begin{equation}\label{weightedfrontier}
    (1+y A_0)^\Delta\le A_0
    \quad\Longrightarrow\quad
    \sum_{F\in\mathcal F(U)}y^{|F|}\le A_0^{|U|}.
\end{equation}
The claim holds for any subfamily. Induct on
$|U|+\max_F|F|$, treating an empty family separately. If $U$
is empty, only the empty edge set is possible. Otherwise
choose $x\in U$ and group the sets by the exact subset $B$
of selected edges incident to $x$. Delete those edges, remove
$x$ from $U$, and add the opposite endpoints of $B$ to form
$U'$. Every remaining component meets $U'$. For fixed $B$
the remaining set determines the original one. We have
$|U'|\le|U|-1+|B|$, and the induction parameter drops by at
least one, including when $B$ is empty. Thus the sum is at most
\[
       A_0^{|U|-1}\sum_{B\subseteq E(x)}(yA_0)^{|B|}
       =A_0^{|U|-1}(1+y A_0)^{\deg(x)}\le A_0^{|U|}.
\]
This argument includes all edges of a cycle. Taking $U$
to be a single vertex and removing the empty set gives the
rooted bound $A_0-1$.

Put $y=2u e^{c_R}/(R-1)$. For each fixed nonempty horizontal
edge set our price sum, including its labels and choices of
$S$, is at most $q^{-1} y^k$ at a prescribed entry.
By \eqref{weightedfrontier} the sum of the next prices is
at most
\[
       q^{-1}\left(e^{-a\tau}+A_0-1\right).
\]
At a specified crossing the first block must contain the
bond, so we may bound its positions by rooting at one fixed
endpoint. The price is at most $2q^{-1}(A_0-1)$.
On a chain there are at most $k+1$ positions through a vertex
and at most $k$ through a bond. Thus $A_0=(1-y)^{-2}$ works
for $0\le y<1$, and the first price at a crossing is at
most $2q^{-1}y/(1-y)^2$.

For use in the estimates of Sections~\ref{boundary} and
\ref{swap}, one may take a common crossing constant
$2(A_0-1)/(1-q)$ by summing $q^\ell$ over layers $\ell\ge1$.
It bounds both the two-leg charge and the marked-family charge.
All other steps of Lemma~\ref{tree} apply with the new choices
included in a block. In particular the count never charges a
second time for a block reached by another branch.

\subsection{Numerical choices}

Take $A_0=269/200$. Write $X=16\Delta$ in
\eqref{improvedgraph} and $X=105/4$ in \eqref{improvedchain},
and take $R=X-1/32$. Then $R^2+1/4\le X^2$, giving
\[
       c_R\le\tfrac12,\qquad
       y<\frac{693/200}{X-33/32}.
\]
Here $e^{1/2}<33/20$. On a graph for $\Delta=1,2,3,4$
direct substitution gives $(1+yA_0)^\Delta<4/3$.
For $\Delta\ge5$ we have $\Delta y A_0<37/125$ and
\[
       (1+yA_0)^\Delta\le e^{\Delta y A_0}
                   <e^{37/125}<269/200 .
\]
The exponential estimates here follow by summing the series
through degree six and bounding its tail by a geometric series. On the chain
$y<11/80$ gives $(1-y)^{-2}<269/200$. Finally
$e^{-1/2}<607/1000$ gives
\[
   \frac{21}{20}\left(e^{-1/2}+\frac{69}{200}\right)<1 .
\]
The crossing constant is at most $1449/100$.
The initial shorter layer for occupation inputs only reduces
the nonempty block prices. An odd singleton there still vanishes.
The temporal and spatial discounts now give all the assertions
with the improved rates.

\section{Separate estimates for drift and noise}\label{separate}

The single complex parameter per bond in Section~\ref{signedprice}
multiplies both its deterministic and its stochastic interaction.
As the noise tends to zero, the deterministic term in the complex
growth estimate still limits the radius. We avoid this loss by
expanding just the deterministic interaction in insertion times.
We use a circle only for noise, and average its angular cost before
summing the horizontal choices.

\subsection{The cost of one occupied edge}
For a layer of length $\tau$ and $R>1$, put
\begin{equation}\label{ang98}
 B_R=\frac{\exp\bigl((R^2+\tfrac12)\nu\tau+
               (R^2\nu\tau)^2/4\bigr)}{R-1},\qquad
 w=e^{2h\tau}(1+B_R)-1.
\end{equation}
For $\nu=0$ set $B_R=0$.

\begin{lemma}\label{driftnoise}
In the signed expansion of a connected block on $k$ edges, the
sum of the bounds for its sign sectors is at most $w^k$, before
counting the incident parity labels. The estimate is uniform over
spectator dimensions and applies to both record maps.
\end{lemma}
\begin{proof}
On each edge introduce two switches $s_e,z_e$. The first multiplies
the odd part of the deterministic interaction. The second acts on
each noise coefficient by $D+z_e A$ as in Section~\ref{signedprice}.
All on-site terms are kept. The evaluation at $(1,1)$ is the
physical one and $(0,0)$ leaves only on-site terms on that edge.
Under conjugation at an endpoint both switches change sign.
We take the difference between these two evaluations on every
selected edge, with the same conditioning on unselected edges
as in Section~\ref{signedprice}.

First keep a finite mesh, split at the clock rings. Expand each
deterministic bond exponential in powers of $s_e$, keeping the
noise gates separate. A power $j$ of an insertion on a step of
length $\delta$ costs at most $(2h\delta)^j/j!$ in the record-map
norm. Indeed the generator is a commutator in one copy and a sum
of the two actions in two copies. Each action costs at most $h$,
including after the rotation by the conditioned phases.
Multiplying these scalar series over the steps bounds the sum
for total degree $j$ on this edge by $(2h\tau)^j/j!$.
The angle-dependent factors for the intervening noise gates,
described next, are independent of the insertion degrees.

For a fixed deterministic degree, either use the noise map at
$z_e=0$ or apply its positive-degree difference in $z_e$.
At zero the diagonal stochastic Hamiltonian costs at most one
with the scalar damping of Section~\ref{signedprice}. For the
difference, sum the even and odd kernel bounds on the circle.
At $z_e=R e^{i\theta}$ their sum is
\[
 \frac{1+R}{|z_e^2-1|}\le\frac1{R-1}.
\]
The quadratic-form estimate in Section~\ref{signedprice} uses only
the imaginary part of $z_e$ in its term of first order in the
step length. The damping has already covered the term of second
order uniformly on the disc. Thus for the entire layer the
additional cost on that edge is at most
\[
 \exp\left((2R^2\sin^2\theta+\tfrac12)\nu\tau\right).
\]
For either record map, the two legs have the same bound on their
second moments. Cauchy--Schwarz on the common record gives the
displayed factor once. This uses no independence between copies.
The estimates multiply over the steps by conditioning and over
the parameters by integration. For $x=R^2\nu\tau$, the angular
average remaining after removal of $e^{x+\nu\tau/2}$ is
\[
 \int_0^{2\pi}e^{-x\cos(2\theta)}\frac{\dd\theta}{2\pi}
    =\sum_{j\ge0}\frac{(x^2/4)^j}{(j!)^2}
    \le e^{x^2/4}.
\]
The identity follows by expanding the two exponentials with
arguments $-xe^{\pm2i\theta}/2$ and retaining equal powers.
This proves the bound $B_R$ for the sum over the two nonconstant
noise sectors.

On one edge the constant noise choice requires positive
deterministic degree. The two nonconstant noise choices permit
every deterministic degree. The total cost is therefore at most
\[
             (e^{2h\tau}-1)+e^{2h\tau} B_R=w .
\]
For each edge the parity of the deterministic degree plus the
parity of the noise sector gives the sign label under simultaneous
reversal. Grouping by this label costs no further factor.
In particular the even and odd parts after grouping are exactly
the two differences at the pairs $(1,1),(-1,-1),(0,0)$.
The expansion on the finite mesh is absolutely summable by the
preceding bounds. At those finitely many real switches the maps
converge as in Section~\ref{signedprice}. Hence the grouped norm
bounds pass to the continuous evolution, and the real-switch
description preserves the transport identity~\eqref{conserve}.
Multiplying the edge estimates proves the lemma.
\end{proof}

\subsection{A scalar criterion}

Put $A_*=2-e^{-a\tau}$. The signed count and
\eqref{weightedfrontier} give the following sufficient tests:
\begin{align}
  2\Delta\log(1+w)&<\frac{\log A_*}{A_*}
                                      &&\text{on a graph},\label{gcriterion}\\
  2w&<1-A_*^{-1/2}&&\text{on a chain}.\label{ccriterion}
\end{align}
Indeed, by convexity of the exponential,
\[
 1+\frac{A_*^{1/\Delta}-1}{2A_*}
       \ge \exp\left(\frac{\log A_*}{2\Delta A_*}\right).
\]
Thus \eqref{gcriterion} implies $(1+2wA_*)^\Delta<A_*$.
In the chain case use $(1-2w)^{-2}<A_*$ with $2w<1$.
By strictness, choose $1<A_0<A_*$ close enough to $A_*$,
then $u>1$ close enough to one that
$(1+2uwA_0)^\Delta\le A_0$ or, respectively,
$2uw<1$ and $(1-2uw)^{-2}\le A_0$.
Choose $v>0$ with $q=e^{-v\tau}$ so close to one that
$q^{-1}\le21/20$ and $q^{-1}(e^{-a\tau}+A_0-1)<1$.
The proof of the signed count now applies with $y=2uw$,
and with the crossing constant $2(A_0-1)/(1-q)$.
The initial fractional layer is covered by the same argument
because $w$ is nondecreasing in the length of the layer.
This proves all the asserted implications from the scalar tests.

\subsection{Explicit choices of the layer length}

Write $r=\sqrt{\nu\tau}$. For positive $r$ take $R=\sqrt{2/5}/r$
and set $z=1/R$. We use the bounds
\begin{equation}\label{noise98}
 \log(1+B_R)\le
 \begin{cases}
  (249/100)r,&r\le 1/\sqrt{2016},\\
  (5/2)r,&r\le 1/\sqrt{1200},\\
  (253/100)r,&r\le 1/\sqrt{464}.
 \end{cases}
\end{equation}
Each line applies throughout its own range, including $r=0$.
To verify them put $D=\exp(11/25+r^2/2)$. Then
\[
 \log(1+B_R)=\log(1+(D-1)z)-\log(1-z)
        \le z\left(D+\frac{z}{2(1-z)}\right).
\]
For the three ranges, in order, upper bounds on $(z,D)$ are
\[
 (1/28,777/500),\qquad (1/21,777/500),\qquad
 (3/40,311/200).
\]
For the exponential bounds, sum the series through degree six
at the right endpoint and bound the remaining terms by the
seventh term divided by $1-(11/25+r^2/2)/8$.
Substitution gives \eqref{noise98}.

\begin{proof}[Proof of Theorem~\ref{bridge98}]
For \eqref{bridge} set
\[
 \delta=1-\frac{4\Delta h}{a},\qquad
 y=a\tau=\frac{\delta}{6},\qquad b=\frac{\Delta^2\nu}{a}.
\]
Then $0<\delta\le1$, $b\le\delta^3/336$ and
$r=\sqrt{by}/\Delta\le1/\sqrt{2016}$.
Since $\log(1+w)=2h\tau+\log(1+B_R)$, we obtain
\[
 2\Delta\log(1+w)\le(1-\delta)y+\frac{249}{50}\sqrt{by}
                         < y-2y^2 .
\]
The strict step is $249/(50\sqrt{56})<2/3$.
With $s=1-e^{-y}$ we have $y-y^2/2\le s\le y$, so
\[
 \frac{\log A_*}{A_*}\ge\frac{s-s^2/2}{1+s}
            \ge\frac{y-y^2}{1+y}\ge y-2y^2.
\]
This gives \eqref{gcriterion}.

For the two linear bounds put $\tau=1/(2a)$, so
$A_*>139/100$. Under \eqref{newchain}, set $p=h/a$.
The second line of \eqref{noise98} gives
\[
 \log(1+w)\le p+\frac52\sqrt{\frac{1-28p}{1200}}
 \le\frac{5}{2\sqrt{1200}}<\log(43/40).
\]
Indeed the middle expression decreases from $p=0$.
For the last step use $\log(1+x)\ge x-x^2/2$.
Since $139/100>(20/17)^2$, this proves \eqref{ccriterion}.

Under \eqref{newgraph}, put $p=\Delta h/a$.
The third line of \eqref{noise98} gives
\[
 2\Delta\log(1+w)\le 2p+\frac{253}{50}
                       \sqrt{\frac{1-18p}{464}}
 \le\frac{253}{50\sqrt{464}}<\frac{\log(139/100)}{139/100}
 \le\frac{\log A_*}{A_*}.
\]
Again the right side of the first inequality decreases from $p=0$.
For the strict comparison put $z=39/239$ and use
$\log(139/100)>2(z+z^3/3)$.
The last comparison follows since $\log x/x$ increases up to $e$.
This proves \eqref{gcriterion} and completes the proof.
\end{proof}

\section{Verification and scope}\label{checks}

The formal statements of Theorems~\ref{area}--\ref{bridge98}
use one instrument at each prescribed time. In particular, the
instrument whose parity estimates we prove is the one obtained by
solving the stochastic equation. This identification matters for
an estimate under the physical law, since changing the matrix of a
record changes both its probability and the normalized state on it.

\subsection{The instrument on the given record}

The Lean namespace is \texttt{Monitoring.Bond.Bridge}.
We fix the rates, a finite graph and a cut, putting the modes in $A$
first. There is at least one mode. The input includes the finite
channel data and a jointly measurable real process with independent
Gaussian increments of Wiener variance. The record space carries
independent copies of this process, Poisson clocks, ordered ring
times and the projection labels. In the notation of
\eqref{sde}, one readout per site gives \eqref{rate}. The formal
statements allow several channels. The bounds on the deterministic
edge terms and on the squared norms of the noise coefficients
are imposed on their respective sums on each edge. The coefficients
are deterministic and measurable with the stated norm controls.

Fix $t\ge0$, an ordered ring history and a choice of outcomes.
The construction \texttt{Ito.solve\_paper} gives an adapted solution
starting at the identity. At a ring we project the terminal matrix
of the preceding interval and use the result as the initial value on
the next interval. This prescription includes zero-length intervals.
On each interval the equation in \texttt{Ito.PaperIto} uses stopped
sums with the solution sampled at the left endpoints. The error tends
to zero in mean square uniformly in the observation time. The drift
integrates the pointwise square of each noise coefficient. The
stochastic sum uses its interval average and the given increment.

Here is the distinction between the two drift conventions. Let $B$
be a deterministic noise coefficient and let $B_j$ be its average
on each cell of the $j$th dyadic partition. The product formulas
use $B_j^2$. For a submultiplicative norm on matrices,
\[
 \int\|B_j^2-B^2\|
 \le \bigl(\|B_j\|_{L^2}+\|B\|_{L^2}\bigr)\|B_j-B\|_{L^2}.
\]
The two factors in each product need not commute. The right side
tends to zero. The proof of \texttt{Ito.PaperIto.iff} controls the
accumulated error in the adapted sums. Uniqueness holds for each
prescribed time even when two admissible filtrations differ.

After integration over histories, \texttt{Ito.paper\_limits}
identifies the matrix $K$ with the strong $L^2$ limits of the ordered
exponential products, the successive Euler products and the
simultaneous left-endpoint sums. The initial fraction of a slab
is included. We obtain completeness and equality almost everywhere
with the terminal value of any such solution on the same record.
The exceptional set may depend on the prescribed time.

\subsection{Bounds and rate parameters}

The conclusion \texttt{Dual.Claims} first chooses parameters
independent of system size and then quantifies over the system
and record data. For each fixed set of these data the same $K$
serves all input states and all orders. In Lean, $U$ and $V$
denote $u$ and $v$ in \eqref{coh}. The time discount on a slab of
length $\tau$ is $1/r$, where $r=\exp(V\tau)\le21/20$.

For \eqref{static}, \texttt{Dual.paper\_static} allows every $U>1$
and $0<V<a-4U\Delta h$. The distinction between $U$ and $r$
allows the shell sum in \eqref{shellsum} to use the prescribed
spatial weight even for arbitrarily short slabs. The chain takes
$\Delta=2$. For the noisy alternatives of Theorems~\ref{area}
and~\ref{graphs}, the declarations \texttt{Dual.paper\_chain\_white}
and \texttt{Dual.paper\_graph\_white} give $U=r=21/20$ and
$V=(a/2)\log(21/20)$. The three conditions of
Theorem~\ref{bridge98} correspond, in order, to
\texttt{Dual.paper\_chain}, \texttt{Dual.paper\_graph} and
\texttt{Dual.paper\_cubic}. The first two take $\tau=1/(2a)$.
The third takes $\tau=(1-4\Delta h/a)/(6a)$.

The coherence estimates include the finite spectator. The
mean entropy bounds apply to arbitrary density matrices and
to normalized amplitudes with a finite reference space.
For even Gaussian states the proof constructs a finite pure
Gaussian dilation from the Wick identities. The Gaussian and
occupation estimates use the same rate bounds on the initial
fractional slab. They yield the $|A|$ transient and the
transient-free bound, respectively. The exponential moment at
orders at least one half includes the improvement for occupation
inputs. The graph estimates imply the stated lattice and
whole-system bounds.

The supplement lists the hypotheses and theorem names, with
source digests for 867 Lean modules and axiom reports for 535
distinct declarations. The reported dependencies are propositional
extensionality, classical choice and the quotient axiom. The
kernel replay covers the safe declarations in these modules.
The principal statements specify the conclusions verified in
Lean. The intermediate numerical estimates and the finite tests
below have separate checks.

\subsection{Finite checks}

There are three finite tests with integer arithmetic.
\texttt{check.py} checks a prescribed pair of final parity
patterns on two layers of a three-site chain. It compares the
exterior summation with all 8,192 labeled terms across four
records and the two final patterns. The program
\texttt{check\_graph.py} uses a triangle. It includes a pairing
rotation and a bond with an intervening fermion sign. The test
leaves the final labels away from the root free. It verifies
the grouped maps, including 1,080 nonzero groups with an omitted
chord. It then checks the marked expansion, including families
with multiple marks, for both the swap and a real exponential,
and compares the latter at the final and minimum interfaces.
The same program checks the tree encoding on all rooted connected
edge sets of the complete graph on five vertices.

Finally \texttt{check\_modes.py} uses three four-mode instruments
with rotated singular bases. It includes zero singular ratios,
ties, zero-weight records, a coherent superposition of vacuum and
full occupation, and an input with a spectator. It checks
completeness, the two flip identities per mode, the degree bound,
and 3,072 instances of the squared-norm comparison for the two
opposite real exponentials. The separate program \texttt{check\_rates.py} verifies the numerical
inequalities in Sections~\ref{signedprice} and~\ref{separate} using
rational arithmetic.

\needspace{8\baselineskip}
\section*{Acknowledgment}
I asked that the formal verification of this paper be carried further.
I gave priority to checking the main theorems of the papers under
consideration for journal submission.
Astra, an AI assistant from OpenAI, selected the strong-monitoring
problem, developed the component expansion, the two-copy and
singular-mode arguments, and the estimates for mixed noise and
deterministic hopping. Astra wrote the manuscript, the Lean proofs
and the test programs. For this version Astra extended the formalization
to the stochastic equation and the full set of conclusions and
rates in the four main theorems, and checked the resulting proofs.

\end{document}